\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{question}[theorem]{Question}
\newtheorem{introthm}{Theorem}

\title{Winding numbers in solid and liquid helium}
\author{Banica 2.2, Claude 5.6 and Codex 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
How much of the motion of helium atoms can we hear? In a crystal, local exchanges can produce macroscopic cycles with zero total winding $W$, and we show that a bounded number of vacancies does not change this. We prove exponential decay of the twist response at low vacancy density for bosons and fermions. In the liquid we relate $W$ to the total momentum by a finite Fourier transform and prove positivity results for $\kappa_4(W)$. In Landau's model the higher even responses at one temperature determine the entire dispersion and give the critical velocity. For $m$ acoustic branches we prove that $m$ temperatures suffice and that fewer can fail. We also study critical winding in a cube and the relation with third sound in a film.
\end{abstract}

\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a row of $L$ atoms on a circle. Move the first atom one step to the right by exchanging it with its neighbor. Do this again, and stop after $L-1$ exchanges. We have made a single cycle of length $L$. One atom has moved $L-1$ steps to the right, and each of the others has moved one step to the left. The sum of the steps is zero.

There is a second way of obtaining exactly the same permutation. Move all the atoms one step to the left, simultaneously. This time the sum is $-L$. If we know where each atom started and where it arrived, we still have no way of deciding which of these experiments we made.

In a periodic box we add the displacements in one direction, following each particle across the boundary. Dividing by the period gives an integer $W$, the winding number. The example shows that a permutation alone does not determine $W$.

For helium the paths are in imaginary time. The variance of $W$ measures the response to a twist of the boundary conditions, by Pollock and Ceperley \cite{pce}. The cycles of the endpoint permutation enter the description of the superfluid transition going back to Feynman \cite{fey}.

The distinction is particularly simple in a fully occupied crystal. Every local exchange gives zero to the sum. The permutation can meanwhile become quite interesting, and in solid helium-3 its cycles enter the magnetic properties of the system \cite{solid}. Let us now make some room for the atoms to move. For each jump of an atom there is an opposite jump of an empty site. Is it enough to have a small positive concentration of such sites?

\begin{introthm}
On a periodic crystal of bounded degree with $O(L^d)$ sites take hard-core bosons or fermions with finitely many spin states, local exchanges of bounded total rate per site, and finite-range hopping of strength $t$. At each fixed $T>0$ there is $x_0>0$ such that at vacancy fraction $x\leq x_0$ all fixed positive order twist cumulants are exponentially small in $L$. This holds at fixed particle number and at fixed fugacity, using the mean fraction in the latter case.
\end{introthm}

For bosons there is a probabilistic interpretation. In the fermionic case a closed history carries a sign, and the curvature can even be negative in a small box. There is also a simple criterion which puts no restriction on the exchange energies. If a site has at most $z$ neighbors, the same conclusion holds at every concentration for $(z-1)(e^{t/T}-1)<1$.

One can also ask the question in the other direction. Suppose that a twist has a macroscopic effect. How many particles must be involved in long cycles? Here it is important to specify how we follow the atoms when an exchange leaves all occupation numbers unchanged.

\begin{introthm}
Consider the bosonic model on boxes with volume and number of sites comparable to $L^d$, $d\geq2$, with a fixed local exchange table of bounded size and range. At fixed positive temperature, if $L^{2-d}E(W^2)$ is bounded below by a positive constant, then
$$E\left(\sum_{l_i\geq\varepsilon L}l_i\right)\geq cL^{d/2}$$
for some $\varepsilon,c>0$, both for the lengths $l_i$ of the atomic cycles and for those of the vacancy cycles.
\end{introthm}

This is a lower bound, not a macroscopic one. In dimension 3 it gives a multiple of $L^{3/2}$ atoms out of about $L^3$, and leaves open whether a flow requires a positive fraction of the atoms in long cycles. In the other direction the answer is clear. Long cycles do not require a flow, even when there are vacancies which move.

\begin{introthm}
On a cubic torus of side $L$ in dimension $d\geq3$ take spinless bosons with nearest-neighbor exchanges of rate $J$ and hopping $t>0$, and keep the number $r\geq1$ of vacancies fixed. By the theorem of Klippel \cite{kl} on random interchange, if $J/T$ is large enough there is $c>0$ such that a single cycle contains at least $cL^d$ atoms with probability at least $c$, for all large $L$. The even cumulants of $W$, at any fixed order, are $O((C/L)^L)$ for some $C>0$.
\end{introthm}

For example, on a cubic lattice of side $24$, with about $1$ empty site in $185$, we find a cycle containing on average nearly $39$ percent of the atoms when we count all occupied swaps. If we leave these swaps out, the largest cycle on the same histories contains about one ten-thousandth of the atoms. The partition function at every twist is identical in the 2 descriptions.

What happens in a liquid? There is no longer a list of sites. There is instead a conserved quantity, the total momentum. On a circle of length $L$ its values are multiples of $2\pi\hbar/L$. Thus for $N$ atoms we can compare 2 integer random variables, the winding $W$ and the momentum index $I$ in a given direction.

\begin{introthm}
For $N$ identical bosons on a continuum torus with a real translation-invariant position potential and the usual Gibbs path integral, put $a=\beta N\hbar^2/(mL^2)$. The sequences
$$e^{k^2/(2a)}P(W=k),\qquad e^{2\pi^2aj^2/N^2}P(I=j)$$
are $N$-periodic and are related by a finite Fourier transform. For $N\leq4$ the fourth cumulant of $W$ is strictly positive. This positivity holds for all $N$ for pair potentials with absolutely summable Fourier coefficients which are $\leq0$ off the origin.
\end{introthm}

The last hypothesis means attraction, the potential being lowest when 2 atoms coincide. Helium with its repulsive core is on the opposite side. The fourth cumulant is of interest because it enters the cubic response of the current. In the theory of Landau \cite{La,Lab} this response can be computed from the dispersion $E(p)$ of the excitations. Conversely, for a curve of the phonon-maxon-roton type one can recover $E$ from the first 3 odd coefficients of the relative current at the temperatures $T_0/n$, $n\geq1$, as proved in \cite{liquid}.

Suppose now that we have access to only one temperature. Write $\Phi(\beta,w)$ for the negative free energy per unit volume of independent bosonic excitations at relative speed $w$, with $\beta=1/T$. Put $D_j=\partial_w^{2j}\Phi(\beta,0)$. These are the bulk response coefficients associated to the even winding cumulants. The distinction between the finite box and the bulk response matters here.

\begin{introthm}
In $3$ dimensions let $E$ be continuous on a prescribed momentum interval $[0,R]$ or $[0,\infty)$, with $E(p)\geq v_*p$ for some $v_*>0$. For any $T>0$ and $j_0\geq2$, the numbers $D_j$ at this temperature, $j\geq j_0$, determine $E$. In particular
$$\lim_{j\to\infty}\left(\frac{D_j}{(2j)!}\right)^{-1/(2j)}=\inf_{p>0}\frac{E(p)}p$$
gives the Landau velocity without reconstructing the dispersion.
\end{introthm}

There is no bound here on the number of turns of the curve. There is a price to pay in the number of orders required. Even the curvature at the roton minimum can escape an arbitrary finite collection of such measurements. For the first few orders the method gives inequalities which one can check directly on neutron data.

A dispersion with several turns still gives one energy at each momentum. What if at the very same momentum the gas has several elementary excitations? The experiment then adds their responses. In this more general problem the number of temperatures has a precise meaning.

\begin{introthm}
Let $m$ independent radial branches $E_i$ in dimension $3$ be continuous on $[0,\infty)$, with $E_i(p)\geq v_*p$ for a common $v_*>0$ and $E_i(p)=O(p)$ at zero. For any fixed $j_0\geq2$, the sums of their $D_j$ for $j\geq j_0$ at any $m$ distinct positive temperatures determine the unordered energies at every momentum, with multiplicities. For fewer temperatures uniqueness can fail even for smooth branches strictly ordered on $p>0$.
\end{introthm}

For instance, with $2$ acoustic branches, even exact knowledge of the whole nonlinear response at one temperature need not distinguish 2 different pairs. A second temperature, however close to the first, removes the ambiguity for exact data.

Finally, what do second and third sound measure? A resonator can operate at fixed entropy while the winding cumulants are isothermal. In a film, a pulse can travel along an open strip, where there is no longitudinal winding number at all. Even on closing the strip into a ring the answer depends on its shape. These questions connect the film and bulk problems of \cite{film,liquid}.

The paper is organized as follows. Sections 1-3 concern exchanges and the motion of vacancies. Sections 4-6 deal with hopping, long cycles and the choice of labels. Section 7 gives the numerical results for the crystal. Sections 8-9 concern the finite liquid and the fourth cumulant. Sections 10-11 deal with the inverse problem. Section 12 concerns critical winding and sound.

\section{Cycles inside a crystal}

To see where the permutation comes from, place an atom at every site of a periodic crystal. A local rearrangement can carry the atoms around a polygon and restore the original set of occupied sites. The spin at a given site may have changed. This is the origin of the permutation operators used to describe solid helium-3 in \cite{solid}.

Let the crystal have $M$ sites, period $L$ in the first direction and volume $V$. We begin with $N=M$ atoms of mass $m$. Let $P$ run over a list of oriented cyclic exchanges, with lengths $l_P$ and energies $J_P=J_{P^{-1}}>0$. Include a transposition only once. Each move has specified displacements on the covering space, opposite for inverse moves. Use $k_B=1$ and put $\beta=1/T$.

Run independent Poisson clocks of rates $J_P$ for a time $\beta$. Let $\sigma$ be the product in time order and $c(\sigma)$ its number of cycles, including fixed points. With $n$ spin states, the partition function is
$$Z=e^{\beta\sum_PJ_P}E\left(\eta(\sigma)n^{c(\sigma)}\right)$$
where $\eta(\sigma)$ is $1$ for bosons and the permutation sign for fermions. Indeed, expand the exponential and take the spin trace. The spin must be constant along each cycle. For fermions the weight is $(-1)^N(-n)^{c(\sigma)}$. The first factor matters when summing over $N$. The cases of interest are $n=1$ for helium-4 and $n=2$ for helium-3.

The total first displacement of an exchange is $LW_P$ with $W_P$ an integer. Twist the amplitude by $e^{i\varphi W_P}$. For a history put $W=\sum W_P$, with repetition. Writing $F=-T\log Z$ we have
$$\frac{Z(\varphi)}{Z(0)}=\langle e^{i\varphi W}\rangle,\qquad \rho_s=\frac{m^2L^2}{\hbar^2 V}F''(0)=\frac{m^2L^2}{\hbar^2\beta V}\langle W^2\rangle$$
by reversal symmetry. The brackets mean the normalized trace expansion. For bosons these are probability averages, and we also write $E$. For signed weights we use $\rho_s$ to denote the twist response, without presupposing positivity.

\begin{center}
\begin{tikzpicture}[scale=.6]
\foreach \s in {0,8.2}{\draw[gray] (\s-.5,-.5) rectangle (\s+5.5,3.5);
\foreach \x in {0,...,5}\foreach \y in {0,...,3}\fill[brown!60] (\s+\x,\y) circle (.09);}
\foreach \a/\b in {1/1,2/1,3/1}{\draw[blue,thick,->] (\a+.12,\b-.06)--(\a+.88,\b-.06);}
\draw[blue,thick,->] (4,1.12)--(4,1.88);
\foreach \a in {4,3,2}{\draw[blue,thick,->] (\a-.12,2.06)--(\a-.88,2.06);}
\draw[blue,thick,->] (1,1.88)--(1,1.12);
\foreach \x/\y in {1/1,2/1,3/1,4/1,4/2,3/2,2/2,1/2}\fill[magenta] (\x,\y) circle (.1);
\foreach \a in {0,1,2,3,4}{\draw[blue,thick,->] (8.2+\a+.12,1)--(8.2+\a+.88,1);}
\draw[blue,thick] (13.32,1)--(13.7,1);\draw[blue,thick,->] (7.7,1)--(8.08,1);
\foreach \x in {0,...,5}\fill[magenta] (8.2+\x,1) circle (.1);
\node at (2.5,-1) {$W_P=0$};\node at (10.7,-1) {$W_P=1$};
\end{tikzpicture}

{\small A local exchange, and an exchange which goes around the torus.}
\end{center}

\begin{theorem}
If every exchange has $W_P=0$, the twist response vanishes at every temperature for either statistics. For spinless bosons with arbitrary exchanges and temperature-independent energies we have
$$U=-\sum_P J_P,\qquad \rho_s=\frac{m^2L^2}{\hbar^2V}\sum_PJ_P W_P^2$$
where $U$ is the exchange contribution to the internal energy.
\end{theorem}

\begin{proof}
The first assertion holds on each history. In the second case the spin trace is $1$. Thus $\log Z(0)=\beta\sum_P J_P$, and the Poisson formula gives
$$E(e^{i\varphi W})=\exp\left[\beta\sum_PJ_P(\cos(\varphi W_P)-1)\right]$$
by pairing the inverse moves. Differentiating gives the 2 formulas.
\end{proof}

In particular the exchanges of spinless atoms make no contribution to the heat capacity in this model. The geometric obstruction to flow is the one used by Ceperley and Bernu \cite{cbe} for the perfect crystal. See also Ueltschi \cite{uel} on the distinction between infinite cycles and condensation.

Put $g_{l,L}=M^{-1}\sum_{l_P=l}J_P$. If each leg has length at most $s$, then $L|W_P|\leq sl_P$. At bounded site density this gives
$$\rho_s\leq \frac{m^2Ms^2}{\hbar^2 V}\sum_{l\geq L/s}l^2g_{l,L}$$
for spinless bosons. Thus a common summable majorant for $l^2g_{l,L}$ suffices for decay. Merely bounding the sum uniformly is insufficient. On the unit cubic lattice include a ring around each row in the first direction at rate $1/L$ in each orientation. Then $g_{L,L}=2/L^2$ and the response stays constant.

To control a cycle, join the sites of each exchange which actually occurs. The cycle stays inside one connected component. We give a form of the resulting estimate which also handles dependent events.

\begin{lemma}
Let random subsets $e$ of a finite set be present with joint inclusion probabilities for distinct subsets bounded by the products of numbers $u_e$. Suppose
$$\sup_y\sum_{e\ni y}u_e(\#e-1)<1$$
with a uniform margin, and the subset sizes are uniformly bounded. Then the size of the component of a site has a uniform exponential tail. The same holds for unbounded sizes if $\sup_y\sum_{e\ni y,\,\#e\geq2}u_e r^{\#e}$ is uniformly bounded for some $r>1$.
\end{lemma}

\begin{proof}
Write $C_y$ for the component and mark an arbitrary subset of its vertices with weight $s$ per mark. The sum of the weights is $(1+s)^{\#C_y}$. In the bipartite graph of sites and present subsets, choose a tree joining the marks to $y$ and prune unmarked branches. Each used subset has a parent site and a nonempty selection of other sites as children.

Take expectations, use the product bound on the distinct subsets, then allow repetitions in the upper bound. With height counted in subset generations the sums are bounded by
$$B_0=1+s,\qquad B_{i+1}=(1+s)\exp\left[\sup_y\sum_{e\ni y}u_e(B_i^{\#e-1}-1)\right]$$
since the choices at a site form an unordered collection. More explicitly each incident subset gives a factor at most $1+u_e(B_i^{\#e-1}-1)$, bounded by its exponential. The exponent vanishes at $1$ and its right derivative there is uniformly below $1$, with a uniform quadratic remainder by the size assumption. Thus for small $s>0$ a constant just above $1$ bounds every $B_i$. Taking the height larger than the graph size proves the claim.
\end{proof}

Different types of events with the same support can be kept as separate vertices. For the Poisson clocks take $u_P=1-e^{-\beta J_P}$. In a fixed homogeneous finite-range table the condition holds even at
$$T=\sum_l l(l-1)g_l$$
when the table is nonempty, by the strict inequality $1-e^{-u}<u$ for $u>0$.

The qualification about the table matters. On the complete graph of $M$ sites let each pair have rate $T/(M-1)$. Again $2g_2=T$. The probability that the component of a given site is a tree of size $k$ with one ring per edge tends to
$$\lim_{M\to\infty}\binom{M-1}{k-1}k^{k-2}(M-1)^{1-k}\exp\left[-\frac{\binom{k}{2}+k(M-k)}{M-1}\right]=\frac{e^{-k}k^{k-1}}{k!}$$
by Cayley's tree formula. Each transposition joins 2 cycles because its endpoints were in different components of the preceding forest. The resulting permutation on the tree is a single cycle. Stirling's formula and summation over fixed $k$ show that the mean cycle size is unbounded.

\section{Empty sites}

Remove an atom, and allow a neighboring atom to jump into the empty site. Repeating this operation makes the empty site move through the crystal. The idea of using mobile defects to explain a possible superfluid response in a solid goes back to Andreev and Lifshitz \cite{ali} and Chester \cite{che}. See Prokof'ev and Svistunov \cite{psv} for the role of defects in a supersolid. We study a specified hard-core model. Whether a real crystal has a stable gas of vacancies is a separate issue, discussed for helium-4 by Boninsegni et al.\ \cite{bkp}.

At each site take an empty state and $n$ occupied states. Use the hard-core subspace of the bosonic or fermionic Fock space, with the creation and annihilation operators projected onto that subspace. Put
$$H=H_{\rm hop}+\sum_P H_P,\qquad H_{\rm hop}=-t\sum_b K_b,\qquad H_P=-J_P\eta(P)U_P$$
where $t>0$, and $\eta(P)$ is $1$ for bosons and the permutation sign for fermions. The operator $U_P$ permutes the spins on the support of $P$ when it is full and is zero otherwise. The sum includes the adjoints. On an unoriented bond $b=\{u,v\}$ we use
$$K_b=\sum_{\alpha=1}^n(a^*_{v\alpha}a_{u\alpha}+a^*_{u\alpha}a_{v\alpha})$$
with the usual fermionic signs in the fermion case. It interchanges one atom and one vacancy, and vanishes otherwise. We assume $W_P=0$ throughout the vacancy problem.

Take periodic lattices with $M=O(L^d)$, degree at most $z$ and first step components bounded in absolute value by $s_0>0$. The exchanges have bounded support size and uniformly bounded incident sum
$$B=\sup_y\sum_{P\ni y}J_P$$
unless expressly stated otherwise. The number of vacancies is $r=M-N$. We write $Z_r$ for the physical trace in that sector, and $Z=\sum_r\zeta^r Z_r$ for the grand canonical partition function at vacancy fugacity $\zeta>0$. Equivalently add $-T\log\zeta$ per vacancy. Up to a constant this gives the atom chemical potential $\mu=-T\log\zeta$. Use $x=r/M$ or $x=E(r)/M$, respectively.

A jump through displacement $b$ acquires the factor $e^{i\varphi b_1/L}$. We also use $b$ for an oriented displacement in this formula. Expand in the exchanges and hops and take the trace, so the set of occupied sites closes in imaginary time. Following each vacancy at every hop gives closed loops after possibly several periods. Denote their total winding by $W_0$.

\begin{theorem}
We have $W=-W_0$ on every closed history. For a homogeneous crystal put $s^2=\frac12\sum_e e_1^2>0$, summing over the neighbors of one site, and $m_*=\hbar^2/(2ts^2)$. Then
$$\frac{\rho_s}{\rho}\leq\frac{\min(x,1-x)}{1-x}\frac m{m_*}$$
for either statistics and in either ensemble, with $\rho=m(1-x)M/V>0$.
\end{theorem}

\begin{proof}
Every hop gives opposite displacements, and the other exchanges contribute zero. For the bound differentiate $F(\varphi)=-T\log Tr(e^{-\beta H_\varphi})$ at $0$. With $A=H'_0-\langle H'_0\rangle$ and $H_0$ denoting the untwisted Hamiltonian we obtain
$$F''(0)=\langle H''_0\rangle-\int_0^\beta\frac{Tr(e^{-(\beta-u)H_0}A e^{-uH_0}A)}{Z(0)}\,du\leq\frac{t}{L^2}\sum_b b_1^2\langle K_b\rangle$$
since the integral has a squared Hilbert-Schmidt norm as integrand. The operator $|K_b|$ is the projector onto exactly one occupied endpoint. Its expectation is at most both $2x$ and $2(1-x)$. Now $\sum_b b_1^2=Ms^2$, which gives the formula.
\end{proof}

Keeping the actual one-hole probability on each bond can improve the estimate. Bounds by the kinetic energy in a given direction were studied by Paramekanti, Trivedi and Randeria \cite{ptr}. For spinless bosons with one vacancy the exchange energy is a constant by translation invariance. The small momentum expansion of its hopping band gives precisely the mass $m_*$ along our axis.

The sign of the curvature deserves some care. Take a ring of $3$ sites with $2$ fermions and no exchanges. A turn of the vacancy swaps the atoms. The signed weight of winding $j$ is proportional to
$$I_{3|j|}(2\beta t)n^{\gcd(2,j)}(-1)^j$$
where $I_k(2u)=\sum_{a\geq0}u^{2a+k}/(a!(a+k)!)$ for $k\geq0$. Indeed the first factor sums the ordered positive and negative steps of a walk with displacement $3j$. The second is the spin trace. Thus $\langle W^2\rangle=-(\beta t)^3/(3n)+O((\beta t)^5)$ for small $\beta t$.

There is a useful magnetic interpretation of the model with no spin. Suppose that the only exchanges are transpositions of adjacent occupied sites at rate $J$. Write $n_y$ for the occupation, so the exchange Hamiltonian is $-J\sum_{\{u,v\}}n_un_v$.

\begin{proposition}
On a regular lattice of degree $z$ this spinless Bose model is the spin $1/2$ ferromagnet with couplings $2t,2t,J$ and field $h=\mu+zJ/2$. Reversing $h$ interchanges $x$ and $1-x$ and preserves the winding variance.
\end{proposition}

\begin{proof}
Put $n_y=S_y^3+1/2$ and identify creation with $S_y^+$. The hop is $2(S_u^1S_v^1+S_u^2S_v^2)$. Expanding $n_un_v$ gives the field and a constant. A spin rotation by $\pi$ about the first axis reverses the field and the twist. The result follows also at fixed number by interchanging occupied and empty sites.
\end{proof}

At $J=0$ the cubic model at zero field has Bose condensation at sufficiently low temperature by the XY ordering results of Dyson, Lieb and Simon \cite{dls} and Aizenman et al.\ \cite{aiz}. For $J>2t$ on the hypercubic lattice in dimension at least $2$, Kennedy \cite{ken} gives low-temperature coexistence at $h=0$. These are ordering statements. A lower bound on twist curvature would require a further argument.

\section{Few vacancies}

Fix a positive temperature. Even a very long cycle of the atoms cannot give a current unless some vacancies travel around the sample. In a Bose system one can bound the probability of a given vacancy loop by deleting it. For fermions we need to keep track of cancellations. We start by estimating what it costs to keep several sites empty for an entire period.

Write $Z$ for either untwisted trace. For a set $A$ of $a$ sites let $Z_A$ be the trace of the exponential of the Hamiltonian compressed to states empty on $A$. In particular no hop touching $A$ is allowed. This is different from projecting the exponential at time zero. Put
$$B_*=\begin{cases}0&\text{for bosons}\\ B&\text{for fermions}\end{cases}\qquad D=B+zt$$
with the Hamiltonian and rates of Section 2.

\begin{lemma}
We have $Z_A/Z\leq b^a$. At fugacity $\zeta$ one can take
$$b=\frac{\zeta}{n e^{-\beta B_*}+\zeta}$$
and at vacancy fraction $x<1$ in either ensemble one can take $b=e^{\beta(D+B_*)}x/(1-x)$.
\end{lemma}

\begin{proof}
First work at fixed fugacity. Delete all interactions meeting $A$. The remaining bath has partition function $Z_{\rm bath}$, with $Z_A=\zeta^a Z_{\rm bath}$. Use its Gibbs state and take independent sites on $A$ with weights $\zeta$ for a vacancy and $e^{-\beta B_*}$ for each spin. This is a trial state for the Gibbs variational principle. Hops touching $A$ have mean zero. In the Bose case the deleted exchange energy has expectation $\leq0$, since the occupation basis gives entrywise positive or zero weights in the untwisted Gibbs matrix. For fermions each removed exchange costs at most its rate times the probability that its support is occupied. Charge its rate to any one of its sites in $A$. The total cost is bounded by $B_*$ times the expected number of occupied sites in $A$. All operators in the decoupled Hamiltonian are even, so the factorization also holds in the ordered fermionic representation. We obtain
$$Z\geq Z_{\rm bath}(\zeta+n e^{-\beta B_*})^a$$
which proves the fugacity estimate.

For the comparison between sectors omit chemical potentials. Starting with $r-1$ vacancies and $N=M-r+1$ atoms, remove one particle. Denote eigenvectors before and after removal by $i,j$, and their energies by $E_i,E_j$. The weights
$$w_{ij}=\sum_{y,\alpha}|\langle j|a_{y\alpha}|i\rangle|^2$$
have row sums $N$ and column sums $nr$. Indeed after removal there are $r$ empty sites and each admits $n$ spins. On the initial sector we have
$$\sum_{y,\alpha}a^*_{y\alpha}[H,a_{y\alpha}]=-H_{\rm hop}-\sum_Pl_P H_P$$
as can be seen on configurations. A hop survives removal of any of the $N-1$ spectator atoms, and a permutation survives removal of any of the $N-l_P$ spectators off its support. Even operators commute with annihilators there.

The hopping row sum in absolute value is at most $Nzt$. The exchange sum on the right has absolute expectation at most $NB$, since each $l_P J_P$ on an occupied support can be charged once to each of its sites. Thus $\sum_j w_{ij}(E_j-E_i)\leq ND$. Apply Jensen to $e^{-\beta(E_j-E_i)}$ with weights $w_{ij}/N$, multiply by $Ne^{-\beta E_i}$ and sum. This gives
$$nrZ_r\geq (M-r+1)e^{-\beta D}Z_{r-1}$$
for $1\leq r\leq M$.

At fixed $r\geq a$, fill all of $A$ with independent uniform spins in the compressed Gibbs state. The same energy estimate and the added entropy give $Z_{r-a}\geq n^a e^{-\beta a B_*} Z_A$. Iterate the ratio inequality to get the claimed bound. For $r<a$ the trace is zero. Finally multiply the ratio inequality by $\zeta^r$ and sum to get $nx\geq\zeta e^{-\beta D}(1-x)$ in the grand ensemble. Substitution in the first estimate finishes the proof.
\end{proof}

We use the following meaning of exponential suppression. For some $\delta,c>0$ and all sufficiently large $L$ we require
$$\sup_{|Im\,\varphi|\leq\delta L}\left|\frac{Z(\varphi)}{Z(0)}-1\right|\leq e^{-cL}$$
where the twist counts the total first displacement divided by $L$. This estimate implies exponential decay of every fixed positive order derivative of $\log Z$ at zero by Cauchy's formula. It also implies decay of the stiffness, since the geometric factor is polynomial.

\begin{theorem}
For either statistics the twist is exponentially suppressed if $b e^{\beta zt}<1$ with a uniform strict margin, for either applicable choice of $b$ in the lemma. In particular at each fixed $T>0$ this holds for
$$\frac{x}{1-x}<e^{-2\beta D}$$
with a uniform strict margin in either ensemble.
\end{theorem}

\begin{proof}
Use the time-ordered expansion in individual exchanges and hops, keeping the chemical potential when present. Draw the vacancy lines in a closed history. Each loop $\gamma$ has $l_\gamma$ strands over one period, $k_\gamma$ jumps, and an integer winding $w_\gamma$. The twist multiplier is
$$\prod_\gamma[1+(e^{-i\varphi w_\gamma}-1)]$$
because the atoms contribute the opposite winding. Expand this product. The term selecting no loops gives $Z(0)$. We call the selected loops marked.

Fix the marked paths including their jump times, and put $a=\sum l_\gamma$, $k=\sum k_\gamma$ over this selection. Between consecutive marked jumps the marked vacancies stay on a fixed set $A$ of $a$ sites. The entire sum of unmarked histories there is the exponential of the compressed Hamiltonian for that time interval. In fact all terms off $A$ are allowed, and all hops touching $A$ must be absent. At a marked jump the specified oriented hop is $t$ times a partial isometry between the 2 compressed spaces. It transfers the spin of the atom and includes its sign.

Embed these maps in the whole space by putting zero on the orthogonal complements. Apply trace H\"older with operator norm at the jumps and exponent $\beta/\Delta u$ on an interval of duration $\Delta u$. After division by $Z(0)$ the absolute value of the summed amplitude is bounded by
$$t^k\prod_{\rm intervals}\left(\frac{Z_A}{Z(0)}\right)^{\Delta u/\beta}\leq t^k b^a$$
since the intervals have total length $\beta$. Taking absolute values before summing the unmarked histories would lose the fermionic cancellations.

Root a loop with $l$ strands at a time-zero site and follow it for $\beta l$. For $k$ jumps the ordered times have volume $(\beta l)^k/k!$. To obtain an upper bound we allow all $Mz^k$ choices of root and steps, dropping return and exclusion conditions. For a contributing loop $k\geq L/s_0$, and its twist difference is at most $2e^{\delta s_0 k}$ throughout the strip. Choose $\eta,\delta>0$ with $b\exp(\beta zt e^{\eta+\delta s_0})<1$. The sum per marked loop is at most
$$2M e^{-\eta L/s_0}\sum_{l\geq1}\left[b\exp(\beta zt e^{\eta+\delta s_0})\right]^l$$
by extracting the exponential from the jump count. The time coordinates of distinct loops can be integrated separately, since their relative ordering modulo $\beta$ is fixed by these coordinates off null sets. Divide the ordered collection sum by the factorial of the number of loops. Exponentiating and subtracting $1$ proves the strip estimate.
\end{proof}

For bosons the fugacity criterion reads $\zeta(e^{\beta zt}-1)<n$. In particular $\mu>zt$ suffices for $n=1$. The treatment of the complementary trace allows the spins to be strongly correlated. For another use of low-activity expansions in lattice Bose systems see Fern\'andez, Fr\"ohlich and Ueltschi \cite{ffu}.

\section{Temperature and magnetic field}

At high temperature one can expand all the interactions, as in the study of magnetism in \cite{solid}. Here only the hops can move a vacancy. We can keep the other interactions inside the exponential, including exchanges across the boundary of the set visited by the hops.

\begin{theorem}
Assume that the hopping bonds have degree at most $z\geq2$. All other Hamiltonian terms may be arbitrarily strong provided they preserve every site occupation and carry no twist. In either ensemble and for either statistics the twist is exponentially suppressed if
$$(z-1)(e^{\beta t}-1)<1$$
with fixed parameters. In particular $T\geq zt$ suffices.
\end{theorem}

\begin{proof}
Expand only the hops. Draw an undirected edge for every event, retaining multiplicities. At every vertex the number of arrivals equals the number of departures, since the occupation closes. Thus each connected component $C$ admits an Euler circuit and has its own integer winding $W_C$. A component with $W_C\ne0$ must have at least $L/s_0$ events.

Expand the twist multiplier as a product of $1+(e^{i\varphi W_C}-1)$. Fix the components selected by the second terms, with multiplicities $m_b$ on their bonds. To sum everything else delete every hop touching a selected vertex, obtaining $H'$. In its Gibbs state the omitted hops have mean zero since each selected site occupation is conserved. By the variational principle $Z'\leq Z(0)$.

Reinsert the prescribed events. For each selected component take the difference between twisting all its events and leaving them untwisted. This is legitimate after summing orientations, since a matrix element in the trace must close at every selected vertex. All components with fewer than $L/s_0$ events cancel before we take norms. For $p$ selected components there are $2^p$ terms. A twisted bond operator including its rate has norm at most $t e^{\delta s_0}$ for $|Im\,\varphi|\leq\delta L$. Trace H\"older bounds the semigroup factors by $Z'$. All orderings and times of the events give a volume $\beta^k/\prod_b m_b!$ for $k$ events. Thus the product bound uses
$$\frac{2(\beta t e^{\delta s_0})^{k_C}}{\prod_{b\in C}m_b!}$$
per component with $k_C$ edges.

Choose one Euler circuit per connected multigraph. This assignment is injective because the walk records the multiplicities. Split the walk linearly into runs of one undirected bond, with lengths $d_1,\ldots,d_j$. There are at most $Mz(z-1)^{j-1}$ choices for given lengths. The bound $\prod_b m_b!\geq\prod_i d_i!$ allows separate sums over the runs. Choose small $\eta,\delta>0$ and put $a=\beta t e^{\eta+\delta s_0}$. Our sum per component is at most
$$2Mz e^{-\eta L/s_0}\sum_{j\geq1}(z-1)^{j-1}(e^a-1)^j$$
which converges by strictness. Summing unordered collections proves the assertion. Finally $1/z<-\log(1-1/z)$ gives the temperature stated.
\end{proof}

This proof also gives the high-temperature conclusion from the more restrictive connected expansion for exchange tables. Indeed the hopping part alone of the condition in \cite{solid}, with the hops treated as extra bonds, would require $z(e^{\beta t}-1)e^{2a}(1+a)<\log(1+a)$ for some $a>0$. At fixed particle number the reference spin and occupation state need not factor over sites.

For the spinless Bose model we can do better in a longitudinal field. We need an estimate on following a particle several times around the time circle. The same event can appear again on the next visit, so successive periods cannot be treated as independent.

\begin{lemma}
In a positive time-ordered expansion let the events moving labels be specified permutations on at most $b$ sites, with total incident rate at most $R$. Assume their operators have norm at most their rate and that any restrictions on their use only discard histories. Follow a label for $l$ periods, counting an event only at the first encounter with it. For the number $X$ of distinct events met we have
$$P(X\geq j)\leq(\beta l R)^j/j!$$
for a fixed starting site. The bound applies also to several prescribed starting sites and lengths with total $l$, stopping on failure of any prescribed condition.
\end{lemma}

\begin{proof}
The joint factorial density for distinct events at prescribed times is at most the product of their rates. In fact summing the remaining histories gives a trace of event operators alternating with the full semigroups. Trace H\"older with exponents $\beta/\Delta u$ for the latter bounds their contribution by $Z$. Positivity allows the omission of restrictions after this estimate.

Concatenate the prescribed observation intervals and specify the ordered times of the first $j$ distinct encounters. Their images modulo $\beta$ are distinct off null sets. Between these encounters only already specified events can affect the followed label. Replaying them in order determines the site just before the next new event. For a hop we interchange the atom and vacancy labels. At a new encounter the sum of rates of the possible types is therefore at most $R$. Drop the absence restrictions on all other events, use the factorial density bound and integrate over the ordered simplex of length $\beta l$. This proves the estimate.
\end{proof}

We apply this lemma to a description with 2 colors, occupied and empty. The permutations in this description are auxiliary, and even an interchange of 2 vacancies is allowed.

\begin{theorem}
In the spinless Bose model with bond exchange $J\geq0$ on a regular lattice of degree $z$, let $h=\mu+zJ/2$. At any fixed $T>0$ the grand canonical twist is exponentially suppressed when
$$|h|>\frac z2(2t-J)_+$$
where $u_+=\max(u,0)$. Thus for $J\geq2t$ the only field left open by this result is zero.
\end{theorem}

\begin{proof}
Put $s_i=2n_i-1$ and let $P_{ij}$ interchange both colors, acting as the identity on equal colors. Up to constants the Hamiltonian is
$$-t\sum_{\{i,j\}}P_{ij}+(t-J/2)\sum_{\{i,j\}}1_{s_i=s_j}-\frac h2\sum_i s_i$$
by checking the 4 states on a bond. For the twist we count the steps of the occupied color. Steps of equal colors cancel, so the opposite winding is carried by the empty color. By symmetry take $h>0$.

Expand the transpositions. Closing their paths gives permutation cycles of all sites, each with a constant color. For $J\geq2t$ expand also the equality term as positive events which tie the colors of the meeting cycles. Given the events, a connected group with total cycle length $a$ chooses the empty color with probability $1/(1+e^{\beta ha})$, independently for different groups.

For $J<2t$ keep the equality term in the diagonal weight. Given the transpositions, recolor any prescribed collection of empty cycles as occupied. This is injective on the colorings in question. For total length $l$ the field gains $hl$ and the equality term costs at most $z(t-J/2)l$, since at every time slice precisely $l$ sites change color. In both cases the conditional probability of an all-empty selection is bounded by
$$e^{-\beta gl},\qquad g=h-z(t-J/2)_+>0$$
using in the first case that the touched groups have total length at least $l$.

Expand in marked empty cycles as in Section 3. For $p$ roots with specified lengths totaling $l$, require distinct cycles with these lengths and nonzero winding. Call this event $\mathcal E$ in the uncolored picture. There are $k\geq pL/s_0$ steps on $\mathcal E$, and $k\leq2X$ since each transposition has just 2 incoming legs. The lemma with $R=zt$ gives
$$E(1_{\mathcal E} e^k)\leq\sum_{j\geq0}e^{2j}\frac{(\beta l zt)^j}{j!}=\exp(e^2\beta l zt)$$
where any equality events act without moving a label. For $0<\theta<1$, H\"older raises this bound to the power $\theta$ for $E(1_{\mathcal E}e^{\theta k})$.

Choose $\theta e^2zt<g/2$ and $\delta s_0=\theta/2$. In the strip the twist differences and the conditional color probability together give at most
$$2^p e^{-\theta p L/(2s_0)}e^{-\beta gl/2}$$
after averaging. Sum over the $p$ positive lengths and at most $M^p$ ordered roots. The resulting geometric series over $p\geq1$ is exponentially small.
\end{proof}

Here is the region covered by this result on the cubic lattice, where $z=6$. In the colored part there is no flow, at any temperature $T>0$.

\begin{center}
\begin{tikzpicture}[x=2.3cm,y=.36cm,font=\small]
\fill[magenta!12] (0,6)--(2,0)--(3.4,0)--(3.4,7.5)--(0,7.5)--cycle;
\fill[magenta!12] (0,-6)--(2,0)--(3.4,0)--(3.4,-7.5)--(0,-7.5)--cycle;
\draw[magenta,thick] (0,6)--(2,0)--(0,-6);
\draw[blue,very thick] (2,0)--(3.4,0);
\draw[->] (0,0)--(3.7,0) node[right] {$J/t$};
\draw[->] (0,-7.5)--(0,8.4) node[above] {$h/t$};
\draw[blue,very thick] (2,0)--(3.4,0);
\foreach \x in {2,3}\draw (\x,.2)--(\x,-.2) node[below] {$\x$};\node at (1.13,-.85) {$1$};
\foreach \y in {-6,-3,3,6}\draw (.03,\y)--(-.03,\y) node[left] {$\y$};
\foreach \y in {-2.85,-2.55,-2.2,-1.5,-1.15,-.8,0,.8,1.15,1.5,2.2,2.55,2.85}\fill[brown] (1,\y) circle (1.7pt);
\fill[brown] (0,0) circle (1.7pt);
\node at (2.3,4.4) {no flow};\node at (2.3,-4.4) {no flow};
\node[blue] at (2.8,1.1) {coexistence at low $T$};
\end{tikzpicture}
\end{center}

The dots are the points where the simulations of Section 7 indicate a flow at low temperature, completed by the symmetry $h\to-h$. The lines cannot be moved inwards by arguments valid at all temperatures, if we believe in the usual picture of a dilute Bose gas. Indeed for $J<2t$ the lower line is $\mu=-zt$, the energy of a single atom at the bottom of its band, and above it some atoms enter at $T=0$.

At $J=t$ our result gives a simple test, $\mu>0$ or $\mu<-zt$. The first half even holds for $n$ bosonic spin states. Use a permutation of all $n+1$ colors on each bond, with a diagonal correction $t1_{\text{both empty}}$. Recolor the prescribed empty cycles with one fixed occupied color. The correction cannot increase. The preceding proof applies with $g=\mu$.

\section{How long are the cycles?}

We return to bosons with the original rule for the labels. A hop interchanges a vacancy and an atom. An exchange permutes only atoms. A cycle of length $l$ follows the same history through $l$ periods. We assume bounded leg lengths, incident rates and event sizes uniformly in $L$. We use $M\asymp V\asymp L^d$.

\begin{theorem}
Suppose $d\geq2$ and $\liminf L^{2-d}E(W^2)>0$ at fixed $T>0$. There are $c,\varepsilon>0$ such that in expectation at least $cL^{d/2}$ atoms and at least $cL^{d/2}$ vacancies belong to their respective cycles of length $\geq\varepsilon L$, for all large $L$.
\end{theorem}

\begin{proof}
Put $S=L^{d/2-1}$. First we control the size of rare windings. For a matrix $A$, splitting it into its self-adjoint and skew-adjoint parts in the product formula and applying trace H\"older gives
$$|Tr(e^A)|\leq Tr(e^{(A+A^*)/2})$$
because the skew-adjoint factors exponentiate to unitaries. At twist $-iu/S$ the self-adjoint part of the Hamiltonian changes each hopping strength by the factor $\cosh(ub_1/(LS))$. Thus for every fixed real $u$ we have
$$E(e^{uW/S})\leq\exp\left[C\beta M(\cosh(us_0/(LS))-1)\right]\leq C_u$$
by the operator norm bound on the change. Compare the complex rotations of Koma and Tasaki \cite{kt}. The fourth moment of $W/S$ is uniformly bounded. Interpolation with the second moment gives $E|W|\geq c_1 S$.

Write $s_1$ for a bound on all leg lengths. A winding cycle makes $k\geq L/s_1$ moves. Each event can be met at most $b$ times on one cycle since its incoming legs are distinct. By the encounter estimate in Section 4 the probability from a fixed root of a length $l$ cycle making at least $k$ moves is bounded by
$$\frac{(\beta l R)^j}{j!},\qquad j=\left\lceil k/b\right\rceil$$
which is exponentially small in $k$ when $k>Al$ for $A$ large enough. Sum over roots and lengths. Except on a set of exponentially small probability all winding cycles have $l\geq L/(As_1)$ and contribute at most $As_1l/L$ in absolute winding.

If $N'$ counts the atoms in cycles this long, we have $|W|\leq As_1N'/L$ on the good set. Cauchy-Schwarz and the moment bound control the exceptional set. Hence $E(N')\geq cLS$. Apply the same proof to vacancies using $W_0=-W$.
\end{proof}

Consequently a tail bound $Cl^{-p}$ with $p>d/2$ for the cycle at a uniform site, counting a vacant site as zero, implies vanishing stiffness. Indeed the upper bound $CM(\varepsilon L)^{-p}$ contradicts the theorem on any subsequence of positive stiffness. In dimension $1$ the same tilt with $E(e^{\delta LW})$ costs $e^{O(\delta^2L)}$ for small $\delta$. Integrality and reversal then give exponential decay of all fixed winding moments.

At high temperature there is a direct tail test. Apply the factorial density estimate of Section 4 to distinct exchange types and bonds, integrating once over the time of each. The inclusion lemma of Section 1 applies with $u_P=\beta J_P$ and $u_b=\beta t$. In a homogeneous crystal this gives exponential tails for both species if
$$T>zt+\sum_l l(l-1)g_l$$
where the rates are those of the full crystal. For a root conditioned on occupation multiply the tail bound by $1/(1-x)$, which is harmless at fixed $x<1$.

One can go much further when the number of mobile vacancies is fixed. Now use a cubic torus of unit lattice spacing in dimension $d$, with $M=L^d$, nearest-neighbor hops and a fixed translation-invariant finite-range exchange table. With one vacancy the exchange energy is constant. The exponential of the one-dimensional adjacency matrix on the cover has kernel $I_{|j|}(2\beta t)$ at distance $j$, by the step expansion in Section 2. Hence
$$E(W^2)=\frac{\sum_{j\in\mathbb Z} j^2 I_{|j|L}(2\beta t)}{\sum_{j\in\mathbb Z}I_{|j|L}(2\beta t)}\sim\frac{2(\beta t)^L}{L!I_0(2\beta t)}$$
for one vacancy and spinless bosons. With several vacancies the leading term comes from a single cycle of all the vacancies. They share the work, each of them making the same part of the turn, as in the following picture with 2 vacancies on a circle.

\begin{center}
\begin{tikzpicture}[x=.72cm,y=.8cm,font=\small]
\foreach \x in {0,...,12}\draw[gray!35] (\x,0)--(\x,3.6);
\draw[gray] (-.5,0)--(12.5,0) (-.5,3.6)--(12.5,3.6);
\draw[magenta,very thick] (0,0)--(0,.35)--(1,.35)--(1,.8)--(2,.8)--(2,1.5)--(3,1.5)--(3,1.95)--(4,1.95)--(4,2.7)--(5,2.7)--(5,3.2)--(6,3.2)--(6,3.6);
\draw[blue,very thick] (6,0)--(6,.5)--(7,.5)--(7,1.2)--(8,1.2)--(8,1.6)--(9,1.6)--(9,2.3)--(10,2.3)--(10,2.6)--(11,2.6)--(11,3.35)--(12,3.35)--(12,3.6);
\draw[gray,->] (13.1,0)--(13.1,3.6) node[midway,right] {$\beta$};
\foreach \x/\t in {0/0,6/{L/2},12/L}\node[below] at (\x,-.05) {$\t$};
\end{tikzpicture}

{\small After the time $\beta$ the vacancies have exchanged their places. Together they wind once.}
\end{center}

\begin{theorem}
For spinless bosons with a fixed number $r\geq1$ of vacancies on the cubic torus just described, at fixed $\beta,t>0$ and any fixed $j\geq1$ we have
$$\kappa_{2j}(W)\sim E(W^{2j})\sim P(|W|=1)\sim\frac{2(r-1)!}{M^{r-1}}\frac{I_L(2\beta tr)I_0(2\beta tr)^{d-1}}{I_0(2\beta t)^{dr}}$$
as $L\to\infty$. In particular the leading equivalent is independent of the exchange rates.
\end{theorem}

\begin{proof}
Sum the spinless exchanges into their diagonal attraction. With $B$ the common incident sum remove the constant factor $\exp[\beta(\sum_P J_P-rB)]$ from the trace. Write the remaining trace as a sum over $r$ labeled walks with permuted endpoints, summed over permutations and divided by $r!$. Walks have weight $t$ per jump and ordered Lebesgue times, without a holding factor. Indeed every allowed occupation history has $r!$ initial labelings and each determines a unique endpoint permutation.

The correction to the free walks is a factor $Y$ between $0$ and $e^{\beta rB}$. It vanishes on collisions. Otherwise the energy correction counts the exchanges lost several times in $rB$. In particular $Y=1$ whenever all strands at equal time are farther apart than the exchange range.

A cycle of $l$ walks concatenates into a closed walk of duration $\beta l$. For longitudinal winding $w$ its free weight is
$$M I_{|w|L}(2\beta tl)\left(\sum_{a\in\mathbb Z}I_{|a|L}(2\beta tl)\right)^{d-1}$$
by separation of coordinates. In the denominator the identity permutation dominates by its power of $M$. Its independent roots are uniform and the jump counts are tight conditional on closing. Thus $Y\to1$ in probability there, and the denominator is equivalent to $M^rI_0(2\beta t)^{dr}/r!$.

For the numerator the series bound $I_k(2u)\leq e^{u^2}u^k/k!$ shows that a winding on $l<r$ strands loses a factor $O((l/r)^L)$ against $I_L(2\beta tr)$. This beats every fixed power of $M$. Higher absolute windings are negligible even with a fixed power of $w$ inserted, by the factorial bound. This also handles several winding cycles, using $|\sum_i w_i|^{2j}\leq r^{2j-1}\sum_i|w_i|^{2j}$. There remain $(r-1)!$ permutations with a single cycle and $2$ choices of sign.

Condition this long walk on displacement $L$ in the first direction. By the Bessel series the probability of any backward step in that coordinate is $O(1/L)$. Otherwise the $L$ forward jump times are the order statistics of independent uniform points on $[0,r\beta]$. Their counting function divided by $L$ converges uniformly in probability to $u/(r\beta)$ at time $u$. Consequently the $r$ strands, separated by $\beta$ in concatenated time, have pairwise circular distances at least $L/r-o_P(L)$ in this coordinate for $r\geq2$. Thus again $Y\to1$ in probability. Its uniform bound permits taking expectations. Division gives the equivalent, and products of lower moments in the cumulant are of smaller order.
\end{proof}

For a check take $r=2$, $d=1$, $t=1$ and $\beta=1/2$. Use the gap $i=1,\ldots,L-1$ between the vacancies. Let $A$ be path adjacency on these gaps, $Q$ the diagonal projection onto the endpoints and $R$ the reflection $i\to L-i$. The weight of winding $w$ up to a common factor is
$$[z^{wL}]\,Tr\left(R^w\exp\left[\beta(JQ+(z+z^{-1})A)\right]\right)$$
for nearest-neighbor exchange $J$. Indeed contact saves one lost bond. Each gap change has 2 lifts with opposite total displacements, and an odd turn interchanges the labels. Translation gives the same factor $L/2$ in each sector. Here are the ratios of the variance to the theorem's equivalent.

\begin{center}
\begin{tabular}{|c|ccc|}
\hline
$L$ & $J=0$ & $J=1$ & $J=2$\\ \hline
$8$ & $1.12760$ & $1.00297$ & $0.85101$\\
$16$ & $1.09691$ & $1.02550$ & $0.92881$\\
$32$ & $1.04651$ & $1.01277$ & $0.96315$\\
$64$ & $1.02273$ & $1.00634$ & $0.98123$\\
$80$ & $1.01810$ & $1.00507$ & $0.98492$\\ \hline
\end{tabular}
\end{center}

The program \texttt{extra\_r.py} sums positive terms through degree $L+55$. The row sum bound $4+J$ and $|w|\leq n/L$ at degree $n$ give a geometric bound on the remaining exponential series. This avoids subtracting nearly equal traces. At $L=80$, $J=1$ the variance is already about $2.22\cdot10^{-121}$.

\section{Following the atoms}

Take spinless bosons with a nearest-neighbor attraction $J$. Given an occupation history, how should we follow 2 neighboring atoms through a time interval in which neither site is ever empty? In the microscopic exchange description the atoms trade places at rate $J$. In the description by a diagonal potential they simply stay where they are. In fact there is an entire interval of choices.

\begin{proposition}
For any $0\leq\lambda\leq J$, put independent swap clocks of rate $\lambda$ on doubly occupied bonds, conditional on the occupation history, and retain a diagonal attraction of strength $J-\lambda$. Then every twisted partition function, every winding cumulant and the law of the occupations are independent of $\lambda$.
\end{proposition}

\begin{proof}
On the spinless space the occupied transposition is the identity on the occupied support. Thus
$$-Jn_i n_j=-\lambda U_{ij}n_i n_j-(J-\lambda)n_i n_j$$
where $U_{ij}$ records a swap. On an interval of double occupation of length $u$ the sum over swaps gives $e^{\lambda u}$, restoring the factor $e^{Ju}$. The 2 steps of every swap cancel even at a twist.
\end{proof}

Here is an example with 4 sites on a line, time going up. One vacancy goes from the last site to its neighbor and back, and the occupied sites are the same in both pictures.

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.88cm,font=\small]
\foreach \s in {0,7}{\foreach \x in {0,1,2,3}\draw[gray!40] (\s+\x,0)--(\s+\x,4);
\draw[gray] (\s-.4,0)--(\s+3.4,0) (\s-.4,4)--(\s+3.4,4);
\draw[gray,thick,dashed] (\s+3,0)--(\s+3,1)--(\s+2,1)--(\s+2,2.6)--(\s+3,2.6)--(\s+3,4);}
\draw[magenta,very thick] (0,0)--(0,4);
\draw[blue,very thick] (1,0)--(1,4);
\draw[brown,very thick] (2,0)--(2,1)--(3,1)--(3,2.6)--(2,2.6)--(2,4);
\draw[magenta,very thick] (7,0)--(7,1.8)--(8,1.8)--(8,3.3)--(9,3.3)--(9,4);
\draw[blue,very thick] (8,0)--(8,1.7)--(7,1.7)--(7,4);
\draw[brown,very thick] (9,0)--(9,1)--(10,1)--(10,2.6)--(9,2.6)--(9,3.2)--(8,3.2)--(8,4);
\foreach \s in {0,7}{\fill[magenta] (\s,0) circle (.09);\fill[blue] (\s+1,0) circle (.09);\fill[brown] (\s+2,0) circle (.09);\draw[gray,fill=white] (\s+3,0) circle (.09);}
\fill[magenta] (0,4) circle (.09) (9,4) circle (.09);\fill[blue] (1,4) circle (.09) (7,4) circle (.09);\fill[brown] (2,4) circle (.09) (8,4) circle (.09);
\draw[gray,fill=white] (3,4) circle (.09) (10,4) circle (.09);
\node at (1.5,-.55) {$\lambda=0$};\node at (8.5,-.55) {$\lambda=J$};
\end{tikzpicture}

{\small The same history, followed in 2 ways. We get 3 cycles of length 1, or a single cycle of length 3.}
\end{center}

Thus changing $\lambda$ does change the permutation of the labels. At full occupation we go from singletons at $\lambda=0$ to random interchange at $\lambda=J$. For results on infinite cycles in interchange see Elboim and Sly \cite{es}. For the torus in dimension at least $3$ the recent preprint of Klippel \cite{kl} gives a macroscopic cycle law at large fixed time. We first give a comparison which uses no assumption on that law.

Let $r$ be fixed in a canonical box. For the atomic cycles and for ordinary full interchange of rate $\lambda$ on the same lattice put respectively
$$S=\sum_i(l_i/M)^2,\qquad S_0=\sum_i(l_i^0/M)^2$$
using the number of sites in both denominators. A positive lower bound on $E(S)$ is equivalent to a positive probability, bounded away from zero, of a cycle of length at least $cM$ for some $c>0$. Indeed $S$ lies between the square and the first power of the largest fraction.

\begin{theorem}
For a regular lattice of degree $z$ with $r$ vacancies, we have
$$E(S)\geq\frac{(E(\sqrt{S_0})-r/M)_+^2}{1+\beta z(\lambda+t)r}$$
for the tracking rule of rate $\lambda$. Thus macroscopic cycles of full interchange survive a bounded number of mobile vacancies.
\end{theorem}

\begin{proof}
Sample the closed occupation history first. Complete the swap clocks on the missing time intervals by independent clocks of the same rate. Given the history the completed process has the law of full interchange. Delete the extra rings, and insert the actual hops as transpositions on all $M$ labels, including the holes.

Write $X$ for the number of edits. The total missing duration over all bonds is at most $\beta zr$. The expected number of hops is $t\partial_t\log Z_r=\beta t\langle\sum_b K_b\rangle\leq\beta tzr$ by the row sum bound. Hence $E(X)\leq\beta z(\lambda+t)r$.

A single edit multiplies the final permutation by a transposition conjugated by the later moves. A transposition splits a cycle or joins 2 cycles. Thus one initial cycle can meet at most $X+1$ final cycles. If $r_i$ of its sites are initially vacant, its other $l_i^0-r_i$ sites end in atomic cycles. Apply Cauchy-Schwarz to the intersection sizes and sum over initial cycles. We obtain
$$(X+1)S\geq\sum_i\left(\frac{l_i^0-r_i}{M}\right)^2,\qquad \sqrt{(X+1)S}\geq\sqrt{S_0}-r/M$$
by the triangle inequality. Another Cauchy-Schwarz after averaging proves the claim.
\end{proof}

We can now combine this with the results of Section 5. For random interchange at unit rate on the edges of the cubic torus, run for a time $u$, Klippel \cite{kl} proves for $d\geq3$ and $u\geq u_d$ that the fraction of sites in long cycles converges to a constant $\rho_u>0$, and that the lengths of these cycles, divided by their sum, converge to the Poisson-Dirichlet law of parameter $1$. This is a recent preprint, and it is the only input of the next statement which is not proved here.

\begin{theorem}
Take spinless bosons on the cubic torus of side $L$ in dimension $d\geq3$, with nearest-neighbor exchanges of rate $J$, hopping $t>0$ and a fixed number $r\geq1$ of vacancies, and put $\lambda=J$. By the theorem of \cite{kl}, if $u=\beta J\geq u_d$ we have
$$\liminf_{L\to\infty}E(S)\geq\frac{\rho_u^2}{4(1+2d\beta(J+t)r)}>0,\qquad \kappa_{2j}(W)=O\left(\left(\frac{e\beta tr}{L}\right)^L\right)$$
for any $j\geq1$. Thus there are macroscopic cycles of atoms, mobile vacancies and no flow.
\end{theorem}

\begin{proof}
Let $P_1\geq P_2\geq\ldots$ have the Poisson-Dirichlet law of parameter $1$. The short cycles contribute to $S_0$ at most their maximal length divided by $M$, so $\sqrt{S_0}$ converges in law to $\rho_u(\sum_iP_i^2)^{1/2}$. These variables are bounded by $1$, so the means converge as well. Now $\sum_iP_i^2\leq1$ gives
$$E\left(\sqrt{\textstyle\sum_iP_i^2}\right)\geq E\left(\sum_iP_i^2\right)=\frac12$$
since the size-biased first part is uniform on $[0,1]$. The comparison theorem with $z=2d$ gives the first bound. For the second one use the equivalent found in Section 5, with $I_L(2v)\leq e^{v^2}v^L/L!$ and $L!\geq(L/e)^L$, where $v=\beta tr$.
\end{proof}

For $r=o(M)$ the same comparison gives a mean length at a uniform site of at least $cM/(1+r)$, counting vacancies as zero. It gives no macroscopic lower bound at fixed positive $x$.

Here is a complementary estimate for small $\lambda$ at positive vacancy fugacity. Denote by $a_k$ the number of nearest-neighbor walks of length $k$ from $0$ to $0$ on $\mathbb Z^3$. For the atomic permutation define
$$m_2=E\left(\sum_i(l_i/N)^2\right)$$
using the instantaneous number of atoms $N$ and the value zero for $N=0$.

\begin{theorem}
On the cubic lattice with $J\geq0$ put $q=\zeta e^{6\beta t}$ and
$$H=\sum_{l\geq1}\frac{\zeta^l}{l}\sum_{k\geq2}k(k-1)a_k\frac{(\beta tl)^k}{k!}$$
at fixed positive temperature. If $q<1$ and $H+6(1-e^{-\beta\lambda})<1$, the atomic cycle length at a uniform site has a uniform exponential tail and $m_2\asymp M^{-1}$.
\end{theorem}

\begin{proof}
Sum out the swaps. Regard the spatial range of every vacancy loop as a subset joining all its sites. Every hop stays inside such a range. Independently put rate $\lambda$ clocks on all bonds, using only the rings at double occupation for the actual swaps. The atomic cycle stays inside a component of the vacancy ranges and the bonds with at least one ring.

Given any collection of distinct vacancy loops, delete their jumps and fill their strands with atoms. This preserves all other paths and can only increase the diagonal attractive weight. For prescribed loops the deletion is injective on the remaining histories. Thus their joint factorial measure is bounded by the product of free activities. For a loop of $l$ strands and $k$ jumps the activity is $\zeta^l t^k$ times ordered time measure on $[0,\beta l)$, summed over roots and walks and divided by $l$ for the time-zero choices of root. In particular for distinct spatial ranges we can use the inclusion lemma of Section 1 with $u_e$ equal to the sum of activities having range $e$.

A closed walk of $k\geq1$ jumps visits at most $k$ distinct sites. Sum the incident bound over all possible base sites and use translation invariance. A range of size $s$ contributes the factor $s(s-1)\leq k(k-1)$. Thus the vacancy part is bounded by $H_L$, the displayed $H$ with torus return counts. Since $a_{k,L}\leq6^k$, a summable majorant after summing over $k$ is $(6\beta t)^2l q^l$. Hence $H_L\to H$. The required exponential size moment follows likewise by choosing $u>1$ so close to $1$ that $\zeta\exp(6\beta t u)<1$, and bounding the incidence factor by $ku^k$ for nontrivial ranges. The independent bonds add $6(1-e^{-\beta\lambda})$. This proves the tail bound for large boxes, and the remaining boxes are finite in number.

For the random denominator, the row sum bound gives $Z_r/Z_0\leq\binom{M}{r}e^{6\beta tr}$ since the full crystal maximizes the attraction. Thus
$$P(N<\delta M)\leq\sum_{r>(1-\delta)M}\binom{M}{r}q^r\leq e^{-cM}$$
for small enough $\delta>0$, by the binomial entropy bound. The mean of $\sum_il_i^2$ is $O(M)$ by the tail estimate. Divide by $(\delta M)^2$ on the good set, and use $\sum_i(l_i/N)^2\geq1/M$ when $N>0$ for the reverse bound.
\end{proof}

Take $t=J=1$, $T=2.25$, $h=10$. Thus $\mu=7$, $\zeta=e^{-28/9}$ and $q=e^{-4/9}$. The criterion holds throughout $0\leq\lambda\leq0.20$. Here are details of the numerical inequality. Odd return counts vanish and
$$\frac{a_{2m}}{(2m)!}=\sum_{i+j+k=m}\frac{1}{(i!j!k!)^2}$$
by counting opposite steps on each axis. For $l\leq20$, $k\leq150$ in $H$, use $\zeta<9/200$ to obtain an upper bound $0.437885$. For $l>20$ sum the majorant with $q<0.642$, obtaining $0.041125$. For $k>150$ insert $e^{0.1(k-150)}$ and sum the same majorant with $t$ replaced by $te^{0.1}$ and overall factor $e^{-15}$. This gives $0.000112$. The rational checks in \texttt{checks.py} give $H<0.480$, and $6(1-e^{-0.20/2.25})<0.511$.

The tracking convention can also be specified by a source in the partition function. At fixed $N>0$ multiply each path weight by $\prod_i(1+u e^{vl_i})$. For the resulting trace $Z(u,v)$ we have
$$\partial_u\partial_v^2\log Z(0,0)=E\left(\sum_il_i^2\right)=N^2m_2$$
by differentiating first in $u$. This susceptibility contains information absent from the ordinary twist.

\section{Numerical results for the crystal}

We start with no empty sites. Use the body-centered cubic lattice and the $5$ exchange energies of \cite{solid}, in mK, with spin weight $1$. This deliberately combines the exchange table of solid helium-3 and spinless statistics. It is a permutation experiment. In the actual helium-4 crystal the exchange frequencies are much smaller, as computed by Ceperley and Bernu \cite{cbe}.

The first and second neighbor pairs have energies $0.48,0.067$, the triangles $0.20$, and the 2 types of quadrilaterals $0.28,0.028$. Including orientations and counting each cycle up to its starting point gives
$$g_2=4\cdot0.48+3\cdot0.067,\qquad g_3=24\cdot0.20,\qquad g_4=12(0.28+0.028)$$
per atom. The sufficient temperature in Section 1 is $2g_2+6g_3+12g_4=77.394$ mK. The cycle data suggest a much smaller temperature.

For the Poisson-Dirichlet law of parameter $1$, a deterministic macroscopic fraction $f$ gives $m_2\to f^2/2$. This motivates the estimator $\sqrt{2m_2}$ used here, which can exceed $1$ by sampling error or finite-size effects. For numerical work on this law see Barp et al.\ \cite{bbu}. The nearest-neighbor theorem for interchange does not cover this exchange table.

\begin{center}
\begin{tikzpicture}[x=.284cm,y=3.12cm,font=\small]
\draw[->] (0,0)--(42,0) node[right] {$T$ (mK)};
\draw[->] (0,0)--(0,1.14) node[above] {$\sqrt{2m_2}$};
\foreach \x in {10,20,30,40}\draw (\x,.02)--(\x,-.02) node[below] {$\x$};
\foreach \y in {.5,1}\draw (.25,\y)--(-.25,\y) node[left] {$\y$};
\draw[magenta,thick] plot[mark=*,mark size=1.5pt] coordinates {(6,.95540)(10,.87486)(14,.75679)(17,.65589)(20,.52014)(22,.40214)(24,.24469)(25,.17221)(26,.11669)(27,.08486)(28,.06644)(29,.05484)(30,.04671)(35,.02885)(40,.02209)};
\draw[brown,thick] plot[only marks,mark=*,mark size=2pt] coordinates {(1,1.00076)(2,.99414)(5,.97235)};
\draw[blue,very thick] (0,0)--(40,0);
\node[magenta] at (25,.82) {$L=28$};
\node[brown] at (10.4,1.045) {$L=10$};
\node[blue] at (9,.105) {winding variance};
\end{tikzpicture}
\end{center}

We used $2L^3$ atoms, with $1500$ independent samples per point. The programs \texttt{shuffle.c} and \texttt{crystal.py} draw Poisson counts and order the moves. We give seeds and errors in \texttt{crystal-poisson.txt}. The earlier series in \texttt{crystal.txt} used rounded Gaussian counts and is kept separately. At $25$ mK the new estimates are $0.3611(27),0.2700(22),0.1722(14)$ for $L=10,16,28$, respectively. At $6$ mK and $L=28$ the mean largest fraction divided by the estimator is $0.6272$, close to the Poisson-Dirichlet value $0.6243$. The decrease with size at $25$ mK cautions against locating a transition from a single curve.

For the crystal with vacancies we use a simple cubic lattice, $t=1$ and $J=1$ unless otherwise stated. Similar questions about cycles on other lattices have been studied by Shpani et al.\ \cite{shp}. Our \texttt{holes.c} uses a stochastic series expansion with directed loops, following Sylju{\aa}sen and Sandvik \cite{ss}. At chemical potential $\mu=h-3J$, a bond contributes diagonal weights
$$C,\qquad C+\mu/6,\qquad C+\mu/6,\qquad C+J+\mu/3$$
on the states $00,01,10,11$, respectively, with a constant shift $C$ making them positive. The off-diagonal move has weight $1$. On visiting a diagonal $11$ event we swap the labels with probability $\lambda/(C+J+\mu/3)$. This realizes the conditional clocks of Section 6.

As a check, on the periodic $2^3$ box the opposite bonds double. In the measured direction the hopping amplitude becomes $2\cos(\varphi/2)$. We diagonalize in each particle sector and take the Fourier transform of the trace at $64$ equally spaced angles. Write $v=E(W^2)$ and $K=E(W^4)/v^2-3$ for one axis. The sample columns use $300000$ sweeps with seed $173$.

\begin{center}
\begin{tabular}{|c|cc|cc|}
\hline
$(T,J,h)$ & $v$ by trace & $v$ sampled & $K$ by trace & $K$ sampled\\ \hline
$(2,1,0)$ & $0.40940$ & $0.4087$ & $1.9195$ & $1.9035$\\
$(2,1,3)$ & $0.22308$ & $0.2220$ & $4.5823$ & $4.5182$\\
$(1.2,0.5,-2)$ & $0.77538$ & $0.7767$ & $0.8172$ & $0.8141$\\ \hline
\end{tabular}
\end{center}

The calculations are in \texttt{exact\_twist.py} and \texttt{exact\_cycles.py}. At the first point and $N=2,3,4$ the latter gives $m_2=0.65235,0.55342,0.51399$ with swaps and $0.56672,0.42177,0.33653$ without. The partition sums agree to relative error below $10^{-13}$. The sampled values with swaps are $0.6540,0.5535,0.5139$. We check winding independently by vacancy crossings of a seam and by total atomic displacement.

For a direct comparison, count cycles in both ways in the same run. Write $m_2(J)$ for the choice $\lambda=J$ and $m_2(0)$ for $\lambda=0$. At $T=2.25$, $h=10$ the absence of limiting flow follows from Section 3, and the short-cycle estimate of Section 6 applies at $\lambda=0$. Here $l_{\max}$ is measured with swaps.

\begin{center}
\begin{tabular}{|c|r|c|c|c|c|}
\hline
$L$ & Sweeps & $x$ & $m_2(J)$ & $m_2(0)$ & $E(l_{\max}/N)$\\ \hline
$8$ & $20000$ & $.00554$ & $.24350(63)$ & $.0019662$ & $.4308$\\
$12$ & $10000$ & $.00535$ & $.2141(11)$ & $.0005825$ & $.4050$\\
$16$ & $5000$ & $.00538$ & $.2042(13)$ & $.0002457$ & $.3984$\\
$24$ & $9000$ & $.00541$ & $.19154(73)$ & $.0000728$ & $.3864$\\ \hline
\end{tabular}
\end{center}

The ratio at $L=24$ is $2631\pm10$. There was no nonzero winding in these runs, so that a normalized fourth cumulant cannot be estimated. The near constancy of $M m_2(0)$ agrees with the short-cycle theorem. The behavior of $m_2(J)$ is quite different, although these sizes do not prove a positive limit.

We next look for the temperatures of the 2 transitions. The following picture summarizes estimates from the finite-size scans in \texttt{map.txt} and \texttt{large.txt}, compared by \texttt{lines.py}. The blue points use winding crossings and particle-hole symmetry. The magenta points use the decrease with size of $m_2(J)$ together with $E\sum_i(l_i/N)^4\,/\,m_2(J)^2$, whose Poisson-Dirichlet prediction in a macroscopic phase is $1$. The shaded strip indicates where we have difficulty separating the 2 temperatures.

\begin{center}
\begin{tikzpicture}[x=11cm,y=1.42cm,font=\small]
\fill[gray!15] (.28,0) rectangle (.40,3);
\draw[->] (0,0)--(1.055,0) node[right] {$x$};
\draw[->] (0,0)--(0,3.15) node[above] {$T/t$};
\foreach \x in {.25,.5,.75,1}\draw (\x,.04)--(\x,-.04) node[below] {$\x$};
\foreach \y in {1,2,3}\draw (.008,\y)--(-.008,\y) node[left] {$\y$};
\draw[blue,thick] plot[smooth] coordinates {(0,0)(.022,.48)(.065,.92)(.117,1.26)(.231,1.65)(.29,1.772)(.353,1.856)(.426,1.91)(.5,1.932)(.574,1.91)(.647,1.856)(.769,1.65)(.883,1.26)(.935,.92)(.978,.48)(1,0)};
\draw[blue] plot[only marks,mark=*,mark size=1.6pt] coordinates {(.022,.48)(.065,.92)(.117,1.26)(.231,1.65)(.29,1.772)(.353,1.856)(.5,1.932)(.647,1.856)(.769,1.65)(.883,1.26)(.935,.92)(.978,.48)};
\draw[magenta,thick] plot[mark=*,mark size=1.7pt] coordinates {(.05,2.60)(.135,2.28)(.181,2.11)(.244,1.94)(.291,1.87)};
\draw[magenta,dashed] (.291,1.87)--(.353,1.856);
\node[magenta] at (.155,2.86) {atomic cycles};
\node[blue] at (.54,1.42) {winding};
\node[align=center] at (.61,2.6) {unresolved};
\draw[->] (.50,2.58)--(.345,2.40);
\end{tikzpicture}
\end{center}

At about $5$ percent vacancies the scans suggest atomic cycles near $2.6t$ and flow near $0.8t$. These are interpolations in $x$ between runs at fixed field. Lines guide the eye. In particular the shading is not a confidence interval. The older scans do not contain the block information required to assign a joint error to the 2 crossings.

The same blue points can be compared with the theorems of Section 4, by using the field $h$ instead of $x$. At $J=t$ these exclude a flow for $|h|>3t$ at any temperature, and for $T>t/\log(6/5)\simeq5.485t$ at any field.

\begin{center}
\begin{tikzpicture}[x=1.15cm,y=.72cm,font=\small]
\fill[magenta!12] (-5,0) rectangle (-3,6.3);\fill[magenta!12] (3,0) rectangle (5,6.3);\fill[magenta!12] (-3,5.485) rectangle (3,6.3);
\draw[magenta,thick] (-3,0)--(-3,5.485)--(3,5.485)--(3,0);
\draw[->] (-5,0)--(5.4,0) node[right] {$h/t$};
\draw[->] (-5,0)--(-5,6.9) node[above] {$T/t$};
\foreach \x in {-4,-3,-2,-1,0,1,2,3,4}\draw (\x,.07)--(\x,-.07) node[below] {$\x$};
\foreach \y in {1,2,3,4,5}\draw (-4.95,\y)--(-5.05,\y) node[left] {$\y$};
\fill[blue!12] plot[smooth] coordinates {(-3,0)(-2.85,.48)(-2.55,.92)(-2.2,1.26)(-1.5,1.65)(-1.15,1.772)(-.8,1.856)(0,1.932)(.8,1.856)(1.15,1.772)(1.5,1.65)(2.2,1.26)(2.55,.92)(2.85,.48)(3,0)};
\draw[blue,thick] plot[smooth] coordinates {(-3,0)(-2.85,.48)(-2.55,.92)(-2.2,1.26)(-1.5,1.65)(-1.15,1.772)(-.8,1.856)(0,1.932)(.8,1.856)(1.15,1.772)(1.5,1.65)(2.2,1.26)(2.55,.92)(2.85,.48)(3,0)};
\draw[blue] plot[only marks,mark=*,mark size=1.6pt] coordinates {(-2.85,.48)(-2.55,.92)(-2.2,1.26)(-1.5,1.65)(-1.15,1.772)(-.8,1.856)(0,1.932)(.8,1.856)(1.15,1.772)(1.5,1.65)(2.2,1.26)(2.55,.92)(2.85,.48)};
\node[blue] at (0,.9) {flow};\node[magenta] at (4,3) {no flow};\node[magenta] at (-4,3) {no flow};\node at (0,3.7) {no theorem};
\end{tikzpicture}
\end{center}

The measured curve seems to arrive at the points $h=\pm3t$ when $T\to0$, and if so, nothing is lost in the direction of the field. In the direction of the temperature the theorem is off by a factor of about 3.

For a closer look take $m_2(J)$ near a winding crossing. Define the effective exponent
$$e=\frac{\log[m_2(L_1)/m_2(L_2)]}{\log(L_2/L_1)}$$
for sizes $L_1<L_2$. We use $L_1=16$, $L_2=32$. The last row is a control without attraction. The archived summaries omit $J$. We identify the control by $h=0$, $T=2.017$ and use $J=1$ elsewhere. New runs record both $J$ and $\lambda$.

\begin{center}
\begin{tabular}{|cc|c|ccc|c|}
\hline
$x$ & $J$ & $T$ & $L=8$ & $L=16$ & $L=32$ & $e$\\ \hline
$.29$ & $1$ & $1.772$ & $.20732$ & $.14091$ & $.10697$ & $.398$\\
$.35$ & $1$ & $1.856$ & $.14613$ & $.06624$ & $.02675$ & $1.308$\\
$.50$ & $1$ & $1.932$ & $.07440$ & $.01779$ & $.00340$ & $2.387$\\
$.77$ & $1$ & $1.648$ & $.06322$ & $.01363$ & $.00284$ & $2.263$\\
$.50$ & $0$ & $2.017$ & $.01296$ & $.00230$ & $.00041$ & $2.488$\\ \hline
\end{tabular}
\end{center}

At $x\simeq0.35$ the successive exponents from $8$ to $16$, $16$ to $24$ and $24$ to $32$ are $1.141,1.260,1.376$. For comparison the loop dimension $1.7655$ discussed by Prokof'ev and Svistunov \cite{pdh} would give $2(3-1.7655)=2.469$ for a second moment dominated by such loops. This comparison requires an identification of the loop ensembles. It does not follow from the symmetry of the Hamiltonian.

We therefore repeated the paired experiment at $h=0.8$, $T=1.856$. This time windings are frequent, so we can compare 2 cycle statistics in the presence of the same fluctuating current. The column $C$ gives the covariance of the instantaneous squared fractions summed over cycles with swaps and the squared winding averaged over the 3 axes.

\begin{center}
\begin{tabular}{|c|r|c|c|c|c|c|}
\hline
$L$ & Sweeps & $x$ & $m_2(J)$ & $m_2(0)$ & $v$ & $C$\\ \hline
$8$ & $50000$ & $.3573$ & $.14729(36)$ & $.010313(33)$ & $.4933(28)$ & $.00960$\\
$12$ & $30000$ & $.3550$ & $.09350(34)$ & $.003683(20)$ & $.4919(43)$ & $.00760$\\
$16$ & $20000$ & $.3537$ & $.06630(43)$ & $.001776(19)$ & $.5040(79)$ & $.00628$\\
$24$ & $12000$ & $.3529$ & $.03976(17)$ & $.0006453(56)$ & $.5054(79)$ & $.00436$\\ \hline
\end{tabular}
\end{center}

Between $12$ and $24$ the 2 exponents are $1.233(8)$ and $2.513(15)$. Even their difference is of order $1$ in this range. The 2 tracking rules give exactly the same winding on every sample. These estimates concern finite boxes at a common field, with a small drift in density.

The runs use \texttt{paired.py}, with seeds $4180+L$ at $h=10$ and $48250+L$ at $h=0.8$. We discard one fifth of the indicated sweep count before measurement. Parentheses give errors on the last digits from a delete-one-block jackknife with $20$ blocks per run, propagating independent errors between sizes. The code \texttt{paired\_stats.py} also compares other block sizes. The errors do not include uncertainty in a limiting transition temperature.

\begin{question}
For fixed positive vacancy concentration in the cubic spinless model with $J=t$ and $\lambda=J$, is there a region with $\liminf m_2(J)>0$ and zero limiting stiffness? For this choice of $\lambda$, do the cycle and winding transition temperatures coincide above some $x_c$?
\end{question}

The choice of $\lambda$ is a part of this question. By Section 6 the winding transition belongs to the Hamiltonian, while the transition for the cycles, and so $x_c$ too, belongs to the Hamiltonian together with a rule for following the atoms. Our table at $T=2.25$ shows how much this matters. The comparison with finitely many vacancies leaves the first question open. The scans suggest looking near $x=1/3$ for the second. Changing the tracking rule while holding the Hamiltonian fixed provides a control for such an investigation.

\section{Winding and total momentum}

In the liquid we can compare 2 laws on $\mathbb Z$. Consider $N\geq1$ identical bosons of mass $m$ on a continuum torus of side $L$. Take the ordinary kinetic energy and a real translation-invariant position potential. We assume a self-adjoint Hamiltonian bounded below with trace-class heat semigroup, the usual positive Bose path integral with twist, and the standard periodic boost domain. Bounded real potentials of the indicated kind suffice. Denote by $\Pi$ the total momentum in the first direction and by $I=L\Pi/(2\pi\hbar)$ its integer index. Put
$$c_L=\frac{\hbar}{mL},\qquad a=\frac{\beta N\hbar^2}{mL^2},\qquad b=\frac{2\pi a}{N}$$
and let $W$ be the winding in the same direction. Both laws are symmetric by time reversal.

\begin{proposition}
For real $\varphi$ the winding and momentum transforms satisfy
$$E(e^{i\varphi W})=e^{-a\varphi^2/2}E(e^{b\varphi I})$$
and consequently $\kappa_2(W)=a-b^2\kappa_2(I)$ and $\kappa_{2j}(W)=(-1)^j b^{2j}\kappa_{2j}(I)$ for $j\geq2$.
\end{proposition}

\begin{proof}
Use the twisted trace of Pollock and Ceperley \cite{pce}. Multiplying paths by $e^{i\varphi W}$ imposes a twist on each particle. Gauging the twist into the kinetic energy gives
$$H_\varphi=H+c_L\varphi\Pi+\frac{N\hbar^2\varphi^2}{2mL^2}$$
with a choice of orientation. Since $\Pi$ commutes with $H$ we can take the trace in total momentum sectors. Reversal removes the sign of the linear term in the exponential. Taking logarithms at the origin gives the cumulants, defined as the derivatives of the log moment generating function.
\end{proof}

There is no need to continue a measured characteristic function to imaginary arguments. A single boost of all the particles already reduces the problem to $N$ numbers. Compare the momentum-sector decomposition of S\"ut\H{o} \cite{sut}.

\begin{theorem}
Put $p_j=P(I=j)$ and $B_j=e^{2\pi^2aj^2/N^2}p_j$. Then $B_{j+N}=B_j$ and
$$P(W=k)=\frac{e^{-k^2/(2a)}}{\sqrt{2\pi a}}\sum_{j=0}^{N-1}B_j e^{-2\pi i k j/N}$$
for every $k\in\mathbb Z$. Any $N$ consecutive probabilities of either law determine both laws.
\end{theorem}

\begin{proof}
Boost every particle by $2\pi\hbar/L$ in the first direction. This unitary carries sector $j$ onto sector $j+N$, adding $2\pi^2a(2j/N+1)$ to $\beta H$ there. This proves periodicity and also Gaussian tails. Complete the square in the preceding transform. The characteristic function becomes
$$\sum_{j=0}^{N-1}B_j\sum_{l\in\mathbb Z}\exp\left[-\frac a2(\varphi-2\pi j/N-2\pi l)^2\right]$$
whose Fourier coefficients give the formula. The finite Fourier matrix is invertible.
\end{proof}

In particular $P(W=k)\leq P(W=0)e^{-k^2/(2a)}$, with equality on multiples of $N$. The argument in the first direction works on a rectangular torus as well. A tube at fixed linear density and temperature has $a=O(1/L)$, so its equilibrium winding has exponentially small moments.

For a numerical example, take $2$ bosons on a circle with $L=m=\hbar=1$, $\beta=0.12$ and potential $15\cos(2\pi(x-y))$. At single-particle momentum cutoff $|j|\leq8$, \texttt{duality.py} checks the transform and \texttt{checks.py} compares the finite Fourier prescription with twisted diagonalization at $13$ angles in $[-\pi,\pi]$. The largest difference is below $2\cdot10^{-13}$ and $\kappa_4(W)\simeq0.088060$. A fixed mode cutoff breaks exact boost symmetry. The comparison tests its numerical effect in this example.

Let $G_u$ be the centered integer Gaussian with weights proportional to $e^{-k^2/(2u)}$. Write $f(u)$ and $g(u)$ for its variance and fourth cumulant. Poisson summation of its characteristic function and logarithmic differentiation give
$$f(u)=u-(2\pi u)^2 f(u'),\qquad g(u)=(2\pi u)^4g(u'),\qquad u'=\frac{1}{4\pi^2u}$$
so $0<f(u)<u$. For $u\leq1/(2\pi)$ integrality gives $g(u)\geq f(u)-3f(u)^2>0$. Duality covers the remaining $u$. See Regev and Stephens-Davidowitz \cite{rs} for a general lattice Gaussian inequality.

\begin{proposition}
With $v=E(W^2)$ we have
$$N^2 f(a/N^2)\leq v\leq f(a)<a$$
for every interaction as above.
\end{proposition}

\begin{proof}
For the probability weights proportional to $e^{-c(l+u)^2}$, $l\in\mathbb Z$, the second moment of $l+u$ is minimized at $u=0$. Indeed the ratio of the shifted to unshifted sums is, by Poisson summation and the Jacobi product,
$$\prod_{l\geq1}\left(1-\frac{4q_l\sin^2(\pi u)}{(1+q_l)^2}\right),\qquad q_l=e^{-(2l-1)\pi^2/c}$$
which decreases with $c$. Take a negative logarithmic derivative. Apply this first to $W/N$ conditional on $W$ modulo $N$ and then to $I/N$ conditional on $I$ modulo $N$. The first application gives the lower bound. The second gives $E(I^2)\geq N^2 f(1/(4\pi^2a))$. Substitute in $v=a-b^2 E(I^2)$ and use Gaussian duality.
\end{proof}

A fourth cumulant has no fixed sign for a general symmetric integer variable. The simultaneous integrality of $W$ and $I$ is much more restrictive.

\begin{theorem}
For every potential under consideration $\kappa_4(W)>0$ whenever
$$\frac1a+\frac{4\pi^2 a}{N^2}>3$$
and in particular at all positive temperatures if $N\leq4$. For each $N\geq5$ the Fourier relation alone admits strictly positive probability laws with $\kappa_4(W)<0$.
\end{theorem}

\begin{proof}
If the fourth cumulant were $\leq0$, both laws would have this property. A symmetric integer variable of positive variance $s$ has fourth cumulant at least $s-3s^2$. Both variances are positive by the preceding bounds. Hence
$$a=v+b^2 E(I^2)\geq(1+b^2)/3$$
contrary to the condition. Its left side in the statement has minimum $4\pi/N$.

For the converse put $q=27/50=e^{-1/(2a)}$, $\delta=1/1000$ and take $P(W=k)$ proportional to $c_k q^{k^2}$ with $c_k$ periodic of period $N$. Take $c_0=1$, $c_{\pm1}=1/2$ and $c_k=\delta$ on the other classes. The discrete Fourier transform is
$$(1-\delta)+(1-2\delta)\cos(2\pi j/N)+N\delta 1_{j=0}$$
on the residue classes, hence strictly positive. Inversion and the Gaussian factors produce a positive momentum law with mass $1$ by evaluating the transform at zero.

Put $S_i=\sum_k k^i c_k q^{k^2}$. Then $S_2\geq q$. For $i=0,4$ the 2-sided tail starting at $4$ is at most $(101/99)4^i q^{16}$, since $c_4\leq1/2$ and $(5/4)^4q^9<1/100$. Adding the terms through $3$ gives $S_0<1.55$ and $S_4<0.56$. Thus $S_0S_4<3S_2^2$, as claimed.
\end{proof}

The counterexamples concern pairs of laws. We have no assertion that a pair with this sign is realized by a position potential. The checks are in \texttt{checks.py} and \texttt{extraliquid.py}. For $N=2,3$ one can also see positivity directly. The stripped sequence $e^{k^2/(2a)}P(W=k)$ takes just 2 values, the larger at multiples of $N$. The law is a mixture of centered discrete Gaussians on $\mathbb Z$ and $N\mathbb Z$. Mixing centered laws adds $3$ times the variance of their conditional variances to the mean fourth cumulant.

\begin{question}
Is $\kappa_4(W)$ strictly positive for any number $N\geq5$ of bosons, any position potential and any temperature?
\end{question}

We tested this on a circle, with $V$ a combination of the first 3 cosines with random coefficients of either sign, and with $a$ in the interval where the above criterion fails. The program \texttt{potentials.py} diagonalizes in each momentum sector, and raises the cutoff until $\kappa_4(W)$ is stable to 1 percent. Out of 2000 random samples at $N=5$, with seeds 1 and 2, the cutoff 9 suffices for 1928, and in all these cases we found $\kappa_4(W)>0$. The smallest values come from strong repulsion, where the momentum sectors become equivalent and $W$ approaches the integer Gaussian $G_a$. Here is $\kappa_4(W)$ as a function of $a$, for 5 bosons with $\beta V(x)=2c\cos(2\pi x/L)$.

\begin{center}
\begin{tikzpicture}[x=5.4cm,y=15.5cm,font=\small]
\draw[->] (0,0)--(1.95,0) node[right] {$a$};
\draw[->] (0,0)--(0,.285) node[above] {$\kappa_4(W)$};
\foreach \x in {.5,1,1.5}\draw (\x,.004)--(\x,-.004) node[below] {$\x$};
\foreach \y in {.1,.2}\draw (.012,\y)--(-.012,\y) node[left] {$\y$};
\draw[magenta,thick] plot[smooth,mark=*,mark size=1.2pt] coordinates {(0,0) (0.1,0.0001) (0.2,0.0073) (0.3,0.0379) (0.4,0.0892) (0.5,0.1446) (0.6,0.1907) (0.7,0.2223) (0.8,0.2397) (0.9,0.2454) (1.0,0.2418) (1.1,0.2313) (1.2,0.2158) (1.3,0.1971) (1.4,0.1766) (1.5,0.1555) (1.6,0.1349) (1.7,0.1154) (1.8,0.0974)};
\draw[blue,thick] plot[smooth,mark=*,mark size=1.2pt] coordinates {(0,0) (0.1,0.0008) (0.2,0.0294) (0.3,0.0830) (0.4,0.1134) (0.5,0.1226) (0.6,0.1241) (0.7,0.1233) (0.8,0.1211) (0.9,0.1174) (1.0,0.1121) (1.1,0.1053) (1.2,0.0972) (1.3,0.0881) (1.4,0.0787) (1.5,0.0691) (1.6,0.0599) (1.7,0.0512) (1.8,0.0432)};
\draw[brown,thick] plot[smooth,mark=*,mark size=1.2pt] coordinates {(0,0) (0.1,0.0028) (0.2,0.0629) (0.3,0.0889) (0.4,0.0571) (0.5,0.0295) (0.6,0.0156) (0.7,0.0096) (0.8,0.0069) (0.9,0.0055) (1.0,0.0047) (1.1,0.0041) (1.2,0.0036) (1.3,0.0031) (1.4,0.0027) (1.5,0.0023) (1.6,0.0019) (1.7,0.0016) (1.8,0.0013)};
\node[magenta] at (1.62,.21) {attraction, $c=-.2$};
\node[blue] at (1.78,.066) {free, $c=0$};
\node[brown] at (1.1,.024) {repulsion, $c=1$};
\end{tikzpicture}
\end{center}

The free curve agrees with the exact formula coming from the cycles, discussed in the next section. Attraction makes the fourth cumulant bigger, except at small $a$. Repulsion makes it small, once $a$ is not small, and this is the difficult case for the question.

\section{A sign for interacting bosons}

For free bosons we can condition on the permutation of the endpoints. Each cycle of length $l$ contributes an independent integer Gaussian with parameter $\beta\hbar^2l/(mL^2)$, by concatenation of the free paths. This proves strict positivity of the fourth cumulant for any particle number. There is an interacting version in which it is useful to pass to momentum space and work with 2 copies of the paths.

\begin{theorem}
On a finite continuum torus of dimension $d$, take $N\geq1$ bosons with a pair potential of the form
$$V(x)=C-\sum_{k\in\mathbb Z^d}J_k\cos(2\pi k\cdot x/L),\qquad J_k\geq0,\qquad \sum_kJ_k<\infty$$
at positive temperature. Then $\kappa_4(W)>0$. Moreover $E(\cos(\varphi W))\geq\exp[-\varphi^2 E(W^2)/2]$ for all real $\varphi$.
\end{theorem}

\begin{proof}
Drop the additive constant. In the Bose trace $N!^{-1}\sum_P Tr(Pe^{-\beta H})$ fix a permutation $P$. Use integer momenta in units of $2\pi\hbar/L$. Expanding in the potential gives paths $X(u)\in(\mathbb Z^d)^N$ with $X(\beta)=PX(0)$ up to inverting $P$. An event transfers $k$ or $-k$ between a chosen pair, with measure $(J_k/2)\,du$ for each sign. The remaining weight is
$$\exp\left(-\frac{2\pi^2\hbar^2}{mL^2}\int_0^\beta |X(u)|^2\,du\right)$$
and all contributions are positive or zero. In a fixed total momentum sector the order $j$ term is bounded by the distinguishable-particle free trace in that sector times $(\beta B)^j/j!$, with $B=\binom N2\sum_kJ_k$. Indeed the transfers and $P$ are unitary there, so apply trace H\"older to the free heat factors. The bound also allows summation with exponential weights in total momentum.

Take independent copies $X,Y$ for this same $P$. Keep the merged list of times, pairs and $k$'s, forgetting both the signs and which copy moved. Keep also the coordinatewise parity of $X(0)+Y(0)$. Denote these data by $\mathcal D$. Conditional on $\mathcal D$ and $P$, the paths
$$X_+=X+Y,\qquad X_-=X-Y$$
are independent with the same law. Indeed their initial values can be chosen independently in the specified parity class. At each event the sign $s$ and copy $c=\pm1$ give the pair of signs $(s,cs)$ bijectively. Parities continue to agree, so $X,Y$ can be recovered by division by $2$. The endpoint conditions separate and are identical. The kinetic weight factors by the parallelogram identity.

Let $\Pi(X)$ be the physical first component of total momentum, constant along the path. Conditional on $P$ the mean vanishes by reversal of all momenta. Write $v_P=E(\Pi(X)^2\mid P)$. The mean of $\Pi(X_+)^2$ is $2v_P$, and
$$E(\Pi(X_+)^2 \Pi(X_-)^2\mid P)=2E(\Pi(X)^4\mid P)-2v_P^2$$
by expanding the product. Conditional independence therefore gives
$$2\kappa_4(\Pi(X)\mid P)=Var\left(E(\Pi(X_+)^2\mid\mathcal D,P)\mid P\right)$$
where the variance is over the retained data.

The empty merged list has positive probability. Conditional on it the 2 original copies have the free law for this $P$, and the remaining data are the parities. The same variance identity for this conditional experiment has a strictly positive left side. Indeed on a free permutation cycle of length $l$ all momenta agree, and its contribution to $\Pi$ is a centered integer Gaussian multiplied by $2\pi\hbar l/L$. Different cycles are independent. The Gaussian sign proved in Section 8 applies. The variance for the full experiment is at least the probability of the empty list times this positive conditional variance. Mixing over $P$ preserves strictness. The transform of Section 8 transfers the sign to $W$.

For the global bound let $M_P(s)=E(e^{s\Pi(X)}\mid P)$. The average of $\cosh(s\Pi(X_+))\cosh(s\Pi(X_-))$ is $M_P(2s)$ by the addition formula, while each factor averages to $M_P(s)^2$. Conditioning and Jensen give $M_P(2s)\geq M_P(s)^4$. A further Jensen inequality over $P$ gives $M(2s)\geq M(s)^4$ for the unconditional transform. Iterating at $s/2,s/4,\ldots$ yields $M(s)\geq\exp(s^2 E(\Pi^2)/2)$. Substitution in the winding transform proves the result.
\end{proof}

The hypothesis has a simple physical meaning. We have $V(x)-V(0)=\sum_kJ_k(1-\cos(2\pi k\cdot x/L))\geq0$, so the potential is lowest when the 2 atoms sit on top of each other. The theorem is about bosons which attract each other, in a fixed finite box, and this is the opposite of helium. The sign assumption on the Fourier coefficients is used before the 2 paths are sampled. For repulsive potentials we must rely on Section 8, and on the numerical evidence there. There is, however, an analogous argument with no momentum variables in the classical XY model.

\begin{proposition}
For a finite ferromagnetic XY graph the winding current through a cut has fourth cumulant $\geq0$. The inequality is strict if there is a simple winding circuit of positive couplings. For divergence-free Villain currents the weak inequality holds as well.
\end{proposition}

\begin{proof}
Expand each $e^{K_b\cos(\theta_i-\theta_j)}$, $K_b\geq0$, in traversals of bond $b$. Before integrating angles these have Poisson weights of mean $K_b$ up to constants, with independent fair signs. Integrating imposes conservation of the resulting integer currents. For 2 copies retain only the total number of traversals on each bond. Before conditioning on conservation each traversal has an independent sign $s$ and a fair copy label $c$. The sum and difference use independent signs $s,cs$. Both initial currents are conserved precisely when both transformed currents are. Thus for independent directional windings $X,Y$ the same calculation gives
$$2\kappa_4(X)=Var(E((X+Y)^2\mid\mathcal D))$$
with $\mathcal D$ the retained counts. Compare no events with one traversal per edge of a simple winding circuit to obtain strictness.

For integer currents with weights $\exp(-\sum_b c_b j_b^2)$, $c_b>0$, condition on the common edgewise parity of the sum and difference. The quadratic weight splits, conservation separates and the same identity applies.
\end{proof}

The Villain case is also covered by Regev and Stephens-Davidowitz \cite{rs}. Compare the doubling method of Ginibre \cite{gin} for correlation inequalities and the fourth-order helicity calculation of Minnhagen and Kim \cite{mk}. The directed-loop simulation of Section 7 concerns a quantum model with a different measure. A critical comparison of these systems requires an additional universality hypothesis.

\section{One temperature}

Turn now to the bulk liquid. In a finite periodic box, a velocity $w$ in the twist is equivalent to an angle $\varphi=w/c_L$, with $c_L=\hbar/(mL)$. Write $F_L(w)=-T\log Z(w/c_L)$. The characteristic function of $W$ has modulus at most $1$ and the real momentum transform is at least $1$. Reducing the angle to $[-\pi,\pi]$ in Section 8 therefore gives
$$0\leq F_L(w)-F_L(0)\leq\frac{N\hbar^2\pi^2}{2mL^2}$$
for every $w$. At fixed density the free-energy density difference tends uniformly to zero. Differentiating this limit would erase the response.

We take derivatives at zero first, with $N/V$ fixed in the subsequent limit. The exact finite-volume coefficients are $F_L^{(2j)}(0)/V=(-1)^{j+1}\kappa_{2j}(W)/(\beta Vc_L^{2j})$. The physical assumption in using the model of Landau \cite{La,Lab} is that their fixed-order limits are given by the derivatives of the branch
$$\frac{\rho w^2}2-\Phi(\beta,w)+\Phi(\beta,0),\qquad \Phi(\beta,w)=-\frac1\beta\int\log(1-e^{-\beta(E(|p|)-wp_1)})\frac{d^3p}{(2\pi\hbar)^3}$$
where $\rho=mN/V$ and the integral is over the momentum domain. Here $\Phi$ is minus the excitation free energy per unit volume, as in \cite{liquid}. We keep the dispersion fixed in the differentiation. We work below the critical speed and in the range $\rho_n<\rho$ for the superfluid interpretation.

Let $E$ be continuous on $[0,R]$ or $[0,\infty)$ and $E(p)\geq v_*p$ for a constant $v_*>0$. For $j\geq1$ put $D_j=\partial_w^{2j}\Phi(\beta,0)$ and $\gamma=(2\pi^2\hbar^3)^{-1}$. With the radial variable again denoted by $p$ we have
$$D_j=\frac{\gamma}{2j+1}\int p^{2j+2}\sum_{r\geq1}(\beta r)^{2j-1}e^{-\beta rE(p)}\,dp$$
by the logarithmic series and the spherical average of the $2j$-th power of a direction cosine. Absolute convergence on smaller disks $|w|<v_*$ follows by integrating the majorant with $E(p)-|w|p$ in place of $E(p)$. In particular $D_1=\rho_n$, $D_2=6\chi_3$ for the normal density and the cubic coefficient in the relative current $\Phi_w$.

To keep the model separate from an exact probability law we write its winding predictions as
$$K_2^L=\beta V c_L^2(\rho-D_1),\qquad K_{2j}^L=(-1)^j\beta V c_L^{2j}D_j\quad(j\geq2)$$
where $N,V,L$ merely set the scale. Thus knowledge of each rescaled limiting cumulant at order $2j\geq4$ gives $D_j$ under the above assumption. No uniformity as $j\to\infty$ in a finite box is assumed. The predicted signs alternate from order $4$ on. For a single free atom with $a=0.05$ the exact law $G_a$ has $\kappa_6\simeq9.07\cdot10^{-5}>0$, illustrating the distinction.

For a phonon branch rising to a maxon, descending to a positive roton minimum and increasing again past the maxon energy, the result of \cite{liquid} gives reconstruction from $D_1,D_2,D_3$ at $T_0/n$, $n\geq1$, under the admissibility hypotheses there. This uses the first 3 weighted volumes of the energy sublevel sets. There is a different way of organizing the Bose sum which does not require counting the inverse branches.

\begin{theorem}
Fix $\beta>0$ and $j_0\geq2$. All $D_j$ with $j\geq j_0$ at this one temperature determine the entire continuous radial dispersion on its prescribed domain, subject only to the lower bound above.
\end{theorem}

\begin{proof}
Put $F(p)=e^{-\beta E(p)}$, extended by zero beyond a finite cutoff. Change variables $q=rp$ separately in each term. Then
$$\frac{(2j+1)D_j}{\gamma\beta^{2j-1}}=\int_0^\infty q^{2j+2}G(q)\,dq,\qquad G(q)=\sum_{r\geq1}\frac{F(q/r)^r}{r^4}$$
with a power $r^{-4}$ independent of $j$. Thus we know all even moments of $q^{2j_0+2}G(q)\,dq$. Since $0\leq G(q)\leq\zeta(4)e^{-\beta v_* q}$, where $\zeta$ now denotes the Riemann zeta function, the cosine transform is analytic in $|Im\,z|<\beta v_*$. Its Taylor series at zero determines it throughout the strip. Fourier uniqueness on extending evenly determines $G$ almost everywhere.

For a bounded function $0\leq U\leq1$ form
$$\mathcal T_G(U)(q)=\left[G(q)-\sum_{r\geq2}r^{-4}U(q/r)^r\right]_{[0,1]}$$
where the brackets mean projection onto the interval. This is a contraction in essential supremum with constant at most $\sum_{r\geq2}r^{-3}=\zeta(3)-1=0.2020569\ldots$ by the mean value theorem. The actual $F$ is a fixed point. Hence iteration recovers $F$, and continuity on the given domain recovers $E=-\beta^{-1}\log F$ there, including its endpoint values.
\end{proof}

The inverse from $G$ to $F$ has Lipschitz bound $1/(2-\zeta(3))$. This estimate leaves out the recovery of $G$ from moments, which can be very ill-conditioned. The program \texttt{checks.py} tests the iteration with a known $G$ on a common grid with a common truncation of the Bose sum.

An even anisotropic dispersion on $\mathbb R^3$ can be treated by taking every direction of the drift. The substitution in the vector integral gives all homogeneous moments of each even degree $2j$ of $G(q)=\sum_r r^{-4}F(q/r)^r$, by polarization of the directional powers. Thus we know every moment of $|q|^{2j_0}G(q)\,d^3q$, since the odd moments vanish. Exponential decay and the same contraction give uniqueness.

Here is a quantitative version for finitely many exact orders. It gives a bound on the ambiguity, with no assertion of an optimal rate.

\begin{proposition}
On $[0,\infty)$ assume $E(0)=0$, $E(p)\geq v_*p$ and a common Lipschitz bound on $E$. Fix $\beta,j_0$. If $2$ such curves have identical $D_j$ for $j_0\leq j<j_0+n$, then
$$\sup_{p\geq0}|e^{-\beta E_1(p)}-e^{-\beta E_2(p)}|\leq C(\log(n+2))^{-1/(2j_0+3)}$$
with a constant depending only on the indicated bounds and parameters.
\end{proposition}

\begin{proof}
Put $s=2j_0+2$ and extend $H(q)=q^s(G_1(q)-G_2(q))$ evenly to the line. It is uniformly Lipschitz since the derivatives of $F(q/r)^r$ are bounded almost everywhere by $\beta\,Lip(E)e^{-\beta v_*q}$ for $q>0$. Its Fourier transform with kernel $e^{izq}$ is bounded on $|Im\,z|<a=\beta v_*/2$ and has a zero of order at least $2n$ at the origin. Map the strip to the disk by $\tanh(\pi z/(4a))$. Schwarz's lemma gives
$$|\widehat H(t)|\leq C|\tanh(\pi t/(4a))|^{2n}$$
for real $t$. On $|t|\leq R=(a/\pi)\log(n+2)$ this is at most $C e^{-c\sqrt n}$.

Choose a Schwartz function $K$ of integral $1$ with Fourier transform supported in $[-1,1]$. Convolution with $R K(R\,\cdot\,)$ changes $H$ by at most $C/R$ in supremum norm, and the convolution has norm at most $CR e^{-c\sqrt n}$ by inversion. Thus $\|H\|_\infty\leq C/R$. For $q\geq\delta$ divide by $\delta^s$. Below $\delta$ use the common $G_i(0)=\zeta(4)$ and the Lipschitz bound. Taking $\delta=R^{-1/(s+1)}$ and applying the contraction estimate proves the result.
\end{proof}

To obtain the critical velocity we can dispense with the inversion entirely. The root and the ratio of successive coefficients have the same limit after the appropriate normalization.

\begin{theorem}
With the hypotheses of the single-temperature theorem, put $n=2j$. The Landau velocity satisfies
$$v=\inf_{p>0}\frac{E(p)}p=\lim_{j\to\infty}\left(\frac{D_j}{n!}\right)^{-1/n}=\lim_{j\to\infty}\sqrt{\frac{n(n+1)^2D_j}{(n+3)D_{j+1}}}$$
where the infimum is over the given domain. If the domain is compact and $u(p)=E(p)/p$ extends continuously to $0$ with a unique minimum at an interior $p_*$, smooth there with $u''(p_*)>0$, then
$$\frac{D_j}{n!}\sim\frac{\gamma p_*^2}{\beta}\sqrt{\frac{2\pi v}{u''(p_*)}}\ n^{-5/2} v^{-n}$$
at each fixed positive temperature.
\end{theorem}

\begin{proof}
The estimate $G(q)\leq\zeta(4)e^{-\beta vq}$ gives the upper bound $1/v$ on the limit superior of $(D_j/n!)^{1/n}$ by the gamma integral. Conversely choose a compact interval of positive length inside $p>0$ with $E(p)/p<v+\varepsilon$. At each $p$ keep the nearest positive integer $r$ to $(n-1)/(\beta E(p))$ in the original positive series. By Stirling's formula the $n$-th root of
$$\frac{\gamma p^{n+2}}{(n+1)n!}(\beta r)^{n-1}e^{-\beta r E(p)}$$
tends uniformly on this interval to $p/E(p)$. Integrate and let $\varepsilon$ decrease to zero.

Now $b_j=\log((2j+1)D_j)$ is convex in the discrete index by Cauchy-Schwarz in the moment formula. The root result gives $b_j=2j(\log(2j/v)-1)+o(j)$. Bound $b_{j+1}-b_j$ by the secant slopes from $[j(1-\delta)]$ to $j$ and from $j$ to $[j(1+\delta)]$. After subtraction of $2\log(2j/v)$ the lower and upper bounds are $O(\delta)+o(1)$ for fixed small $\delta$. Sending $\delta$ to zero gives the ratio assertion.

Finally $\sum_{r\geq1} r^{n-1}e^{-ry}\sim\Gamma(n)y^{-n}$ uniformly for bounded $y>0$. The sum-integral error is at most twice the maximum of the unimodal integrand, of relative order $O(y/\sqrt n)$. Insert $y=\beta E(p)$ to get
$$\frac{D_j}{n!}\sim\frac{\gamma}{\beta n(n+1)}\int p^2 u(p)^{-n}\,dp$$
and apply Laplace's method to $\log u$ at $p_*$.
\end{proof}

The minimum is the excitation criterion for a fixed branch. A vessel can lose energy by other mechanisms. At low orders there is also a test requiring no extrapolation.

\begin{corollary}
The bulk predictions obey
$$(a-K_2^L)(-K_6^L)>\frac{25}{21}(K_4^L)^2$$
whenever the momentum domain has positive length.
\end{corollary}

\begin{proof}
Strict Cauchy-Schwarz for consecutive moments of $G$ gives $(5D_2)^2<3D_1\,7D_3$. Use $a=\beta V c_L^2\rho$ and the formulas for the predicted cumulants.
\end{proof}

For a numerical test we use the $23$ knots of \cite{liquid}, based on the neutron dispersion of Godfrin et al.\ \cite{God}, with shape-preserving cubic interpolation and the prescribed endpoint slopes. Put $k=p/\hbar$ in inverse Angstroms. The minimum of $E(p)/p$ occurs near $k=1.96263$ and gives $58.1704$ m/s. The straight line through the origin tangent to the curve there misses the roton minimum at $k=1.918$.

\begin{center}
\begin{tikzpicture}[x=4.6cm,y=3.25cm,font=\small]
\draw[->] (0,0)--(2.57,0) node[right] {$k$ (\AA$^{-1}$)};
\draw[->] (0,0)--(0,1.53) node[above] {$E$ (meV)};
\foreach \x in {.5,1,1.5,2,2.4}\draw (\x,.018)--(\x,-.018) node[below] {$\x$};
\foreach \y in {.3,.6,.9,1.2}\draw (.012,\y)--(-.012,\y) node[left] {$\y$};
\draw[blue!70!black,very thick] plot coordinates {(0.00000,0.000000) (0.02000,0.031623) (0.04000,0.063702) (0.06000,0.096162) (0.08000,0.128928) (0.10000,0.161925) (0.12000,0.195078) (0.14000,0.228313) (0.16000,0.261553) (0.18000,0.294724) (0.20000,0.327752) (0.22000,0.360561) (0.24000,0.393076) (0.25000,0.409200) (0.26000,0.425317) (0.28000,0.457765) (0.30000,0.490408) (0.32000,0.523138) (0.34000,0.555850) (0.36000,0.588436) (0.38000,0.620788) (0.40000,0.652800) (0.42000,0.684364) (0.44000,0.715373) (0.46000,0.745720) (0.48000,0.775298) (0.50000,0.804000) (0.52000,0.831509) (0.54000,0.857590) (0.55000,0.870100) (0.56000,0.882231) (0.58000,0.905489) (0.60000,0.927900) (0.62000,0.949935) (0.64000,0.971148) (0.65000,0.981200) (0.66000,0.990899) (0.68000,1.009472) (0.70000,1.026700) (0.70000,1.026700) (0.72000,1.043411) (0.74000,1.060024) (0.76000,1.075631) (0.78000,1.089325) (0.80000,1.100200) (0.82000,1.109327) (0.84000,1.118335) (0.86000,1.127150) (0.88000,1.135698) (0.90000,1.143905) (0.92000,1.151697) (0.94000,1.159001) (0.96000,1.165743) (0.98000,1.171848) (1.00000,1.177244) (1.02000,1.181855) (1.04000,1.185609) (1.06000,1.188432) (1.08000,1.190249) (1.10000,1.190987) (1.10300,1.191000) (1.12000,1.190590) (1.14000,1.189148) (1.16000,1.186825) (1.18000,1.183782) (1.20000,1.180180) (1.22000,1.176183) (1.24000,1.171952) (1.25000,1.169800) (1.26000,1.167435) (1.28000,1.161529) (1.30000,1.154252) (1.32000,1.145838) (1.34000,1.136521) (1.36000,1.126536) (1.38000,1.116117) (1.40000,1.105500) (1.40000,1.105500) (1.42000,1.093990) (1.44000,1.081039) (1.46000,1.067104) (1.48000,1.052639) (1.50000,1.038100) (1.52000,1.023367) (1.54000,1.007927) (1.55000,0.999900) (1.56000,0.991623) (1.58000,0.974367) (1.60000,0.956475) (1.62000,0.938302) (1.64000,0.920207) (1.65000,0.911300) (1.66000,0.902403) (1.68000,0.884537) (1.70000,0.867200) (1.72000,0.849854) (1.74000,0.832167) (1.76000,0.815203) (1.78000,0.800027) (1.80000,0.787700) (1.82000,0.776916) (1.84000,0.766236) (1.86000,0.756522) (1.88000,0.748639) (1.90000,0.743451) (1.91800,0.741800) (1.92000,0.741824) (1.94000,0.744423) (1.96000,0.750472) (1.98000,0.758766) (2.00000,0.768100) (2.02000,0.780290) (2.04000,0.797152) (2.06000,0.817479) (2.08000,0.840064) (2.10000,0.863700) (2.12000,0.890920) (2.14000,0.921935) (2.15000,0.937400) (2.16000,0.952726) (2.18000,0.984030) (2.20000,1.015400) (2.22000,1.047031) (2.24000,1.079181) (2.26000,1.110985) (2.28000,1.141579) (2.30000,1.170100) (2.30000,1.170100) (2.32000,1.196239) (2.34000,1.220734) (2.36000,1.244289) (2.38000,1.267610) (2.40000,1.291400)};
\draw[blue!70!black] plot[only marks,mark=*,mark size=1.05pt] coordinates {(0.00000,0.000000) (0.25000,0.409200) (0.50000,0.804000) (0.55000,0.870100) (0.60000,0.927900) (0.65000,0.981200) (0.70000,1.026700) (0.80000,1.100200) (1.10300,1.191000) (1.25000,1.169800) (1.40000,1.105500) (1.50000,1.038100) (1.55000,0.999900) (1.65000,0.911300) (1.70000,0.867200) (1.80000,0.787700) (1.91800,0.741800) (2.00000,0.768100) (2.10000,0.863700) (2.15000,0.937400) (2.20000,1.015400) (2.30000,1.170100) (2.40000,1.291400)};
\draw[magenta,thick] (0,0)--(2.4,0.918923);
\draw[magenta,dashed] (1.96263,0)--(1.96263,0.751461);
\fill[magenta] (1.96263,0.751461) circle (2pt);
\node[above] at (1.103,1.20) {maxon};
\node[magenta,above,rotate=15] at (1,.40) {$E=v\hbar k$};
\draw[->] (1.59,1.34) node[above] {roton minimum}--(1.91,.775);
\draw[magenta,->] (2.24,.39) node[below] {tangency}--(1.98,.72);
\end{tikzpicture}
\end{center}

At $1.2$ K, \texttt{velocity.py} gives the following velocity estimates in m/s. The first row uses the $n$-th root of the reciprocal of $\beta n(n+1)D_j/(n!\gamma p_0^3)$ with $p_0=\hbar\cdot10^{10}$ m$^{-1}$, so that the units are correct at each finite order. The second uses the consecutive ratio in the theorem.

\begin{center}
\begin{tabular}{|c|rrrrrr|}
\hline
$n$ & $4$ & $8$ & $16$ & $32$ & $64$ & $128$\\ \hline
Root & $73.256$ & $55.699$ & $58.806$ & $59.136$ & $58.941$ & $58.691$\\
Ratio & $35.642$ & $61.788$ & $59.597$ & $59.008$ & $58.563$ & $58.365$\\ \hline
\end{tabular}
\end{center}

We sum the Bose factor using normalized Eulerian polynomials and compare Gauss quadrature of orders $96$ and $160$ on each knot interval. The ratio need not converge monotonically. These high orders test the model. Measuring them from a finite winding sample would be a different problem.

For the first 3 orders we give the estimates from \texttt{landau.py}. Write $k_j=K_j^L$ in the table, and $Q=D_1D_3/D_2^2$. The temperature is in K, the density is $145.14$ kg/m$^3$, and $N=64$ unless indicated.

\begin{center}
\begin{tabular}{|c|ccccc|}
\hline
$T$ & $k_2$ & $k_4/k_2^2$ & $k_4/k_2^2$ at $N=256$ & $k_6/k_2^3$ & $Q$\\ \hline
$1.0$ & $3.762$ & $.002902$ & $.000726$ & $-.001509$ & $1.2312$\\
$1.2$ & $3.072$ & $.009903$ & $.002476$ & $-.004456$ & $1.2367$\\
$1.5$ & $2.267$ & $.036581$ & $.009145$ & $-.01499$ & $1.2744$\\ \hline
\end{tabular}
\end{center}

All 3 ratios exceed $25/21$. Replacing integrals with discrete momenta in \texttt{box.py} gives $.003015,.01013,.03700$ for the normalized fourth cumulant at $N=64$. The Gaussian standard error estimate $\sqrt{24/M}$ for $M$ independent observations gives about $2.20$ million and $0.161$ million observations for a $3$ standard deviation effect at $1.2$ and $1.5$ K. Temperature dependence of the spectrum is a separate issue at the higher temperature.

Discretizing momentum does not restore periodicity in the drift. For example at $N=64$ the velocity period $2\pi c_L$ is about $69.66$ m/s, already above the estimated Landau velocity. A neighboring image of the bulk branch is outside its domain. The common quadratic image factor $e^{-2\pi^2 k_2}$ therefore gives no general error estimate here.

\section{Several excitation branches}

The same calculation leads to a question about the number of temperatures. Suppose a gas has $m$ independent excitation branches, each counted once. We use $m$ for their number in this section. The measured $D_j$ are the sums over the branches. At a crossing we can at best hope to recover the unordered values, with multiplicities.

\begin{theorem}
Take $m$ continuous radial dispersions on the same prescribed momentum domain as in Section 10. Assume $E_i(p)\geq v_*p$ with $v_*>0$ and $E_i(p)=O(p)$ at the origin. At any $m$ distinct positive temperatures the data $D_j$, $j\geq j_0$ for any fixed $j_0\geq2$, determine
$$\{E_1(p),\ldots,E_m(p)\}$$
as a multiset for every $p$. On the half-line no prescribed collection of fewer temperatures suffices in general, even for smooth branches strictly ordered at every $p>0$.
\end{theorem}

\begin{proof}
Write $\beta_1,\ldots,\beta_m$ for the distinct inverse temperatures and $u_i(p)=E_i(p)/p$ for $p>0$. Moment inversion as in Section 10 gives, on the interior of the domain,
$$G_b(q)=\sum_{r\geq1}r^{-4}\sum_{i=1}^m e^{-\beta_b q u_i(q/r)},\qquad 1\leq b\leq m$$
pointwise by continuity. If the functions $u_i$ were known up to $q/2$, we could subtract all terms with $r\geq2$. We first explain how to recover the values at $q$ from what remains.

Suppose 2 multisets $u,v$ of size $m$ have the same sums of $e^{-\beta_b q x}$ over their elements for every $b$. Put
$$H(t)=\#\{i:u_i\leq t\}-\#\{i:v_i\leq t\}$$
and ignore the zero intervals when counting its sign changes. This integer step function has compact support and total variation at most $2m$. If nonzero it has at most $m-1$ changes of sign, since each costs at least $2$ units of variation in addition to the first and last units. Integration by parts gives $\int H(t)e^{-\beta_bqt}\,dt=0$ for each $b$.

With $k$ changes, prescribe one separating zero at each change, using a jump point when the change is immediate. A nontrivial combination of $k+1$ exponentials vanishing at these $k$ points exists. It has at most $k$ real zeros counted with multiplicity, by dividing by the first exponential, differentiating and using Rolle's theorem inductively. All the prescribed zeros are simple. Hence after a choice of sign its product with $H$ is positive wherever $H\ne0$, apart from endpoints. This contradicts orthogonality. Thus the multisets agree.

The issue is how to start the recovery near zero, where the exponentials become almost identical. Use the power sums $T_j(p)=\sum_i u_i(p)^j$, $1\leq j\leq m$. They are bounded near zero. Invert the Vandermonde system
$$\sum_b a_{jb}\frac{(-\beta_b)^l}{l!}=\delta_{jl},\qquad 1\leq j,l\leq m$$
and set $h_{jq}(z)=q^{-j}\sum_b a_{jb}(e^{-\beta_bqz}-1)$. Then $h_{jq}(z)=z^j+O(q)$ on every bounded complex disk as $q\to0$. On combining the known functions we get
$$q^{-j}\sum_b a_{jb}(G_b(q)-m\zeta(4))=\sum_{r\geq1}r^{-4}\sum_i h_{jq}(u_i(q/r))$$
with the same function $h_{jq}$ for all $r$.

On bounded sets of the vector $T$, the last sum over $i$ is $T_j$ plus a function with Lipschitz constant $O(q)$ in $T$, including at coincident roots. Indeed Newton's identities give the monic polynomial of the roots $u_i$ with coefficients polynomial in $T$. Its companion matrix $C(T)$ is bounded and Lipschitz on bounded sets. The sum in question equals $Tr(h_{jq}(C(T)))$ even for repeated roots. In the Taylor remainder after $z^j$ all terms have degrees $l\geq m+1$ with coefficients bounded by $C_0 q^{l-j}\max_b\beta_b^l/l!$. Use
$$\|B^l-C^l\|\leq lR^{l-1}\|B-C\|$$
for matrices of norm at most $R$ to obtain the asserted estimate.

Compare 2 solutions and let $\omega$ be the supremum of the maximum norm of their power sum differences on $0<p\leq\delta$. Moving the first term to the left gives
$$\omega\leq\left[C\delta+(\zeta(4)-1)(1+C\delta)\right]\omega$$
for small $\delta$. Since $\zeta(4)-1<1$, this forces $\omega=0$. Newton's identities recover the multiset there. Doubling the interval repeatedly and using the first part of the proof gives the result everywhere, with endpoints obtained by continuity.

For sharpness complete the $k<m$ prescribed inverse temperatures to $m$ distinct positive numbers. We may assume $k\geq1$. Choose units for energy and momentum, a slope $c>0$ and constants $1>u_1>\ldots>u_m>0$. This time use
$$x_i(p)=\exp(cp-E_i(p))$$
and take smooth reference functions equal to $(\varepsilon u_i)^{a(p)}$ with $a(0)=0$, $a(p)>0$ for $p>0$ and $a(p)=1$ for $p\geq1$. We can take $a$ increasing up to $1$, flat there. For $p\geq1$ write $x_i=\varepsilon y_i$. The reference vector is $y=u$.

Use the coordinates $S_b(y)=\sum_i y_i^{\beta_b}$. Their Jacobian at $u$ is invertible. Otherwise a nontrivial combination of $y^{\beta_b-1}$ would vanish at $m$ different positive values, impossible by the preceding zero count in $\log y$. On a small closed ball in the maximum norm around $S(u)$ the inverse is smooth, the roots stay ordered inside $(0,1)$, and each map $S\to\sum_i y_i^{r\beta_b}$ has Lipschitz constant at most $Cr$.

Keep the reference below $1$. Prescribe a small nonzero smooth perturbation of one unused coordinate supported inside $(1,2)$, leaving the other unused coordinates unchanged. For $b\leq k$ prescribe recursively
$$\Delta S_b(q)=-\sum_{\substack{r\geq2\\q/r>1}}\frac{\varepsilon^{(r-1)\beta_b}}{r^4}\Delta\left(\sum_i y_i(q/r)^{r\beta_b}\right)$$
where $\Delta$ denotes the difference from the reference. These are precisely the equations $\Delta G_b=0$ after removing $e^{-c\beta_b q}\varepsilon^{\beta_b}$. The sums are locally finite and use arguments at most $q/2$. Choose $\varepsilon>0$ so small that $C\sum_{r\geq2}r^{-3}\varepsilon^{(r-1)\min_b\beta_b}<1$. Induction on successive doubled intervals keeps every coordinate in the ball. A smooth bump flat at its endpoints gives smooth solutions, since the functions agree near $1$ and each newly entering term starts at zero with all derivatives. The energies $cp-\log x_i$ are strictly ordered and bounded below by $cp$. They differ on $(1,2)$ but give the same data at all the prescribed temperatures.
\end{proof}

For example take $m=2$, $\beta_1=1$, $\beta_2=2$, $c=1$, $\varepsilon=0.1$ and $u=(0.8,0.3)$. Increase the second coordinate by a smooth bump of height $0.005$ at $p=1.5$ supported on $[1,2]$, keeping the first transform fixed. The inverse roots of the coordinates $s,t$ are $(s\pm\sqrt{2t-s^2})/2$. Within $0.01$ of $(1.1,0.73)$ in the maximum norm both roots lie in $(0,1)$ and their Lipschitz constants are below $3$. Thus the recursion has bound $6\varepsilon/(8(1-\varepsilon))=1/12$. The largest change in energy is about $0.01664$ at $1.5$ and $0.000167$ at $3$. The check in \texttt{extraliquid.py} evaluates $e^q G_1(q)$ up to $q=32$, using $128$ terms. The omitted terms agree exactly and the differences computed are below $2\cdot10^{-16}$.

The dimension $3$ in the proof is inessential. In dimension $d\geq1$ use the spherical average of the power of the first coordinate in place of $1/(2j+1)$. The radial power is $2j+d-1$ and the weight is $r^{-d-1}$. The same proof works since $\zeta(d+1)-1<1$. This gives an inverse result for independent acoustic excitations in a film or along a line, without assuming that a one-dimensional liquid has positive thermodynamic stiffness.

The number of measured orders is a different question. At any finite set of temperatures consider just $s$ scalar coefficients. Choose $s+1$ disjoint smooth bumps on a regular increasing part of an admissible dispersion with 2 turns. Small linear combinations on a sphere preserve both turns and monotonicity on the chosen part. The continuous map from this $s$-sphere into $\mathbb R^s$ formed by the data takes the same value at some antipodal pair by Borsuk-Ulam. A more local statement is possible.

\begin{theorem}
Let a smooth acoustic dispersion on the half-line satisfy the linear lower bound of Section 10, with a nondegenerate roton minimum at $p_r>0$ and strictly positive derivative on a final half-line. Given any finite collection of $D_j$ at positive temperatures, we can prescribe any positive value of $E''(p_r)$ while keeping all those data and the locations and energies of the turns fixed.
\end{theorem}

\begin{proof}
Discard repeated pairs $(j,\beta)$. The derivatives of the data against smooth perturbations on the final increasing branch have kernels, up to nonzero constants,
$$p^{2j+2}\sum_{r\geq1}r^{2j}e^{-\beta rE(p)}$$
by differentiation under the integral. These kernels are linearly independent on every sufficiently far half-line. In a relation take the smallest $\beta$ present and the largest $j$ for that $\beta$. Divide by $p^{2j+2}e^{-\beta E(p)}$ and let $p\to\infty$. The linear lower bound makes all other terms tend to zero. Repeat to prove independence. Thus evaluations at suitably many points give an invertible matrix, and so do integrals against narrow disjoint smooth bumps near those points.

For target curvature $k>0$ precompose the dispersion near $p_r$ by an increasing diffeomorphism fixing $p_r$ with derivative $\sqrt{k/E''(p_r)}$ there. Use the time-one flow of
$$\frac12\log\left(\frac{k}{E''(p_r)}\right)(p-p_r)\psi((p-p_r)/\delta)$$
with $\psi$ smooth, equal to $1$ near zero and supported in $(-1,1)$. The change in all the data tends to zero as $\delta\to0$ because the affected interval shrinks and the energy stays away from zero there. The change due to the far bumps is independent of this one by disjointness. The inverse function theorem supplies small coefficients canceling the data change exactly. They preserve the derivative sign on their compact supports. The dispersion still has a positive linear lower bound, possibly with a smaller constant.
\end{proof}

This extends the finite-data obstruction of \cite{liquid} to arbitrarily high finite orders under the stated half-line hypothesis. The same proof applies on a finite domain if a regular increasing part away from the turns is affine. Indeed on that interval a relation among the kernels would continue analytically along the increasing affine extension to infinity, giving the same contradiction.

\section{What sound can hear}

For the bulk critical behavior see Campostrini et al.\ \cite{cpr}. Near the transition the independent excitation model is no longer a reliable way of calculating a fourth cumulant. One can instead ask which features of the winding law are constrained by measurements already available for periodic cubes. Write
$$v=E(W^2),\quad R=P(W\ne0),\quad A=E((-1)^W),\quad q=(1-A)/2$$
so $q$ is the probability of odd winding. The number $A$ is the partition function at twist $\pi$ divided by its value at zero. These quantities all refer to a single direction.

\begin{proposition}
For any symmetric integer law with $0<v<\infty$ and finite fourth moment the excess kurtosis satisfies
$$K=\frac{\kappa_4(W)}{v^2}\geq\frac{10v-24R+15q}{v^2}-3$$
with equality precisely for support in $[-3,3]$. When attainable for the given $v,R,A$, the extremal law also minimizes $E(F(W^2))$ for every convex $F$ of finite expectation.
\end{proposition}

\begin{proof}
Put $d(k)=k^4-10k^2+24\,1_{k\ne0}-15\,1_{k\ {\rm odd}}$. For odd $k$ it is $(k^2-1)(k^2-9)$, and for even $k\ne0$ it is $(k^2-4)(k^2-6)$. Thus it vanishes for $|k|\leq3$ and is at least $120$ otherwise. The difference between the 2 sides is exactly $E(d(W))/v^2$.

Write $p_i=P(|W|=i)$. Equality requires
$$p_0=1-R,\qquad p_2=R-q,\qquad p_3=(v+3q-4R)/8,\qquad p_1=q-p_3$$
which give a probability law when all are $\geq0$. For a convex $F$ use the secant through $1,9$ on odd squares and a parallel line through $4$ on positive even squares. Convexity puts all allowed values on or above these lines. Use the actual value at zero. The expectation of this lower function depends only on $v,R,A$, and the displayed masses give equality.
\end{proof}

For the cubic periodic geometry Xu, Sun, Lv and Deng \cite{xu} give critical estimates $v=0.5156(3)$ and $R=0.3787(2)$, and Hasenbusch \cite{has} gives $A=0.32037(6)$ from an antiperiodic boundary in one direction. Identifying the limiting observables of these models in the $3$-dimensional XY universality class, the central values yield
$$(p_0,p_1,p_2,p_3)\simeq(0.6213,0.3373,0.0389,0.0025)$$
for the extremal law and the lower estimate $1.380(19)$ for $K$. The error comes from those of $v,R,A$, taken as independent, and is mostly due to $R$. This is a numerical use of an exact inequality, under the common-limit hypothesis.

To measure the correction, we simulated divergence-free integer currents on an $L^3$ periodic cube with weights $\exp(-\sum_b j_b^2/(2T))$ at the Villain critical parameter $T=0.33306704$ of Xu et al.\ \cite{xu}. This dimensionless parameter is unrelated to the temperature in kelvins. The winding along an axis is the sum of the directed currents in that direction divided by $L$.

Starting from a closed current configuration, fix a tail and move the head to a neighboring site, proposing a unit increment of the oriented bond current. Use the Metropolis rule until the head returns to its tail. A rejected first step counts as a return. For fixed tail the extended chain with a pair of defects satisfies detailed balance. Reversing each excursion proves detailed balance of the return chain for the closed measure. A mixture over tails preserves this measure.

The 2 programs \texttt{villain.c} and \texttt{repeat/villain.c} use seeds $312000+L$ and $7000+L$, discarding $250000$ and $500000$ returns, respectively. Opposite proposals have equal probabilities in each program. Each measures $10$ million returns per size. The errors in the table are delete-one-block jackknife estimates with $250000$ returns per block, pooling the 3 axes within each block.

\begin{center}
\begin{tabular}{|c|ccccc|}
\hline
$L$ & $v$ & $R$ & $K$ & $E(d(W))/v^2$ & $10^5 P(|W|\geq4)$\\ \hline
$8$ & $.4896$ & $.3717$ & $1.333(10)$ & $.0206(22)$ & $3.91$\\
$12$ & $.4939$ & $.3702$ & $1.414(14)$ & $.0339(40)$ & $6.61$\\
$16$ & $.4974$ & $.3732$ & $1.374(13)$ & $.0278(36)$ & $5.72$\\
$24$ & $.5073$ & $.3769$ & $1.384(15)$ & $.0338(48)$ & $6.91$\\ \hline
\end{tabular}
\end{center}

The bound uses the $v,R,A$ of the same law. In particular we cannot add a finite-size correction from this table to the limiting lower estimate and obtain a rigorous limiting value. The $2$ separate estimates of $K$ at $L=24$ are $1.347(22)$ and $1.422(20)$, about 2.5 standard errors apart. The pooled errors in the last lines of the table should be read with this in mind. The program \texttt{analysis.py} also analyzes blocks of $50000$ and $500000$ returns. For comparison, the $20$ entries at the last $4$ parameter choices of the size table in Section 7 give a mean $K=1.387$ and range $1.266$ to $1.499$. Their variances range from $0.471$ to $0.585$. Altogether a value around $1.4$ is plausible, and we do not claim the next digit. Identifying the critical law of liquid helium with that of these cubes is a further physical assumption.

\begin{question}
For a realistic interaction in liquid helium-4, is the fourth winding cumulant positive throughout the superfluid phase? How well does the normalized cumulant agree with the neutron-based prediction below $1.3$ K and with the cubic critical law near $T_\lambda$?
\end{question}

A path integral simulation of the liquid, for instance with the worm method of Boninsegni, Prokof'ev and Svistunov \cite{bps}, could investigate this. The block histograms indicate why the rare tail is worth keeping separately. Observations with $|W|\geq4$ affect the fourth cumulant appreciably even when their probability is below $10^{-4}$.

For bulk sound write $S,C_V$ for entropy and heat capacity per unit volume. Put $s=S/\rho$, $c_S^2=(\partial P/\partial\rho)_s$, $c_T^2=(\partial P/\partial\rho)_T$ and $B=(\rho_s/\rho_n)T S^2/(\rho C_V)$. The nondissipative $2$-fluid equations give
$$c_1^2 c_2^2=c_T^2B,\qquad c_1^2+c_2^2=c_S^2+B,\qquad B=\frac{c_2^2(c_S^2-c_2^2)}{c_T^2-c_2^2}$$
by \cite{liquid}, the last formula assuming $c_2^2\ne c_T^2$. Thus second sound and the indicated thermodynamics give $\rho_s/\rho_n$ and hence the variance coefficient since $\rho_s+\rho_n=\rho$.

The cubic coefficient depends on the experiment. At fixed density we have
$$F(T,w)=F(T,0)+\frac{\rho-\rho_n}2w^2-\frac{\chi_3}4w^4+O(w^6)$$
so the entropy change at fixed temperature is $(\partial_T\rho_n)w^2/2+O(w^4)$. Holding entropy fixed requires a temperature change $-T(\partial_T\rho_n)w^2/(2C_V)+O(w^4)$. Substitute in the isothermal current to get
$$\chi_3^S=\chi_3-\frac{T(\partial_T\rho_n)^2}{2C_V}$$
as in \cite{liquid}. A resonator at fixed entropy can give the opposite sign from the isothermal $\chi_3$ which enters the fourth winding cumulant.

For a film let $a$ now denote the mobile thickness and $\rho_s$ the local superfluid mass density averaged across it. With clamped normal fluid and binding law $\mu(h)=-\alpha/h^3$ we have
$$c_3^2=\frac{\rho_s}{\rho}\frac{3\alpha}{a^3}$$
for third sound, by linearizing mass conservation and superfluid acceleration. The low-temperature model of \cite{film} takes the whole film as mobile.

Equilibration among phase sectors distinguishes the local stiffness from the static twist response, as discussed by Prokof'ev and Svistunov \cite{psd} and tested by Melko, Sandvik and Scalapino \cite{mel}. Here is the calculation in the compact Gaussian phase model, with $T$ in energy units.

\begin{theorem}
Take a periodic rectangle of length $L$ and transverse width $b$ with local phase stiffness $\sigma=\hbar^2\rho_s a/(m^2T)$, and put $r=L/b$. In the compact Gaussian model, including all phase sectors, the longitudinal winding variance is $f(\sigma/r)$, with $f$ the integer Gaussian variance of Section 8. In particular
$$c_3^2=\frac{3\alpha m^2T}{\hbar^2\rho a^4}\,r f^{-1}\left(\kappa_2(W)\right)$$
when the same local stiffness enters the acoustic and phase models.
\end{theorem}

\begin{proof}
The dimensionless energy is $(\sigma/2)\int|\nabla\theta-(\varphi/L)e_1|^2$. A longitudinal phase change $2\pi j$ contributes $u(2\pi j-\varphi)^2/2$, with $u=\sigma/r$. The periodic fluctuations decouple since their derivatives have zero integral. Thus
$$Z(\varphi)\ \propto\ \sum_{j\in\mathbb Z}e^{-u(2\pi j-\varphi)^2/2},\qquad P(W=k)=\frac{e^{-k^2/(2u)}}{\sum_{n\in\mathbb Z}e^{-n^2/(2u)}}$$
by Fourier expansion. The phase winding $j$ and the path winding $k$ are distinct variables. Since $f'(u)=Var_{G_u}(W^2)/(2u^2)>0$ and $f$ ranges from $0$ to infinity by duality, we can invert and substitute in the sound formula.
\end{proof}

At the limiting stiffness $\sigma=2/\pi$ of Nelson and Kosterlitz \cite{nko}, the square has $f(\sigma)=0.63650818$ compared with $\sigma=0.63661977$. The corresponding excess kurtosis is $0.004407$. At $r=4$ we have $u=1/(2\pi)$, the fixed point of Gaussian duality. Thus $f(u)=1/(4\pi)$, exactly half the value from the zero phase sector alone.

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=3.1cm,font=\small]
\draw[->] (0,0)--(12.55,0) node[right] {$r$};
\draw[->] (0,0)--(0,1.23);
\foreach \x in {1,2,4,6,8,10,12}\draw (\x,.018)--(\x,-.018) node[below] {$\x$};
\foreach \y in {.5,1}\draw (.07,\y)--(-.07,\y) node[left] {$\y$};
\draw[gray,dashed] (0,1)--(12,1);
\draw[magenta,dashed] (0,.5)--(4,.5)--(4,0);
\draw[blue,very thick] plot coordinates {(1.00000,0.999825) (1.12500,0.999371) (1.25000,0.998269) (1.37500,0.996076) (1.50000,0.992297) (1.62500,0.986461) (1.75000,0.978173) (1.87500,0.967150) (2.00000,0.953241) (2.12500,0.936418) (2.25000,0.916770) (2.37500,0.894475) (2.50000,0.869783) (2.62500,0.842996) (2.75000,0.814441) (2.87500,0.784459) (3.00000,0.753390) (3.12500,0.721563) (3.25000,0.689286) (3.37500,0.656842) (3.50000,0.624486) (3.62500,0.592443) (3.75000,0.560909) (3.87500,0.530049) (4.00000,0.500000) (4.12500,0.470874) (4.25000,0.442759) (4.37500,0.415721) (4.50000,0.389806) (4.62500,0.365044) (4.75000,0.341450) (4.87500,0.319028) (5.00000,0.297768) (5.12500,0.277654) (5.25000,0.258662) (5.37500,0.240762) (5.50000,0.223921) (5.62500,0.208099) (5.75000,0.193257) (5.87500,0.179353) (6.00000,0.166343) (6.12500,0.154184) (6.25000,0.142833) (6.37500,0.132246) (6.50000,0.122381) (6.62500,0.113198) (6.75000,0.104655) (6.87500,0.096715) (7.00000,0.089340) (7.12500,0.082495) (7.25000,0.076145) (7.37500,0.070259) (7.50000,0.064805) (7.62500,0.059755) (7.75000,0.055081) (7.87500,0.050757) (8.00000,0.046759) (8.12500,0.043064) (8.25000,0.039650) (8.37500,0.036498) (8.50000,0.033587) (8.62500,0.030902) (8.75000,0.028424) (8.87500,0.026139) (9.00000,0.024033) (9.12500,0.022092) (9.25000,0.020303) (9.37500,0.018656) (9.50000,0.017139) (9.62500,0.015742) (9.75000,0.014457) (9.87500,0.013274) (10.00000,0.012186) (10.12500,0.011186) (10.25000,0.010266) (10.37500,0.009420) (10.50000,0.008642) (10.62500,0.007928) (10.75000,0.007271) (10.87500,0.006668) (11.00000,0.006114) (11.12500,0.005606) (11.25000,0.005139) (11.37500,0.004710) (11.50000,0.004317) (11.62500,0.003956) (11.75000,0.003624) (11.87500,0.003321) (12.00000,0.003042)};
\fill[magenta] (4,.5) circle (2.2pt);
\node[blue] at (8.3,.73) {$\displaystyle\frac{\kappa_2(W)}{\sigma/r}\quad\text{at } \sigma=2/\pi$};
\node[magenta,above right] at (4,.5) {one half};
\end{tikzpicture}
\end{center}

As $r\to\infty$ at fixed $\sigma$, the terms $k=\pm1$ give $\kappa_2(W)\sim2e^{-r/(2\sigma)}$ with unchanged local velocity. This is a long-distance model. Near the transition the stiffness runs with scale, with logarithmic size corrections. The time to equilibrate phase sectors can exceed the acoustic period.

\begin{center}
\begin{tabular}{|l|l|l|}
\hline
System & Winding information & Observation\\ \hline
Full crystal & $W=0$ for local exchanges & spin correlations for helium-3\\
Crystal with holes & $W=-W_0$ & vacancy transport\\
Bulk liquid & variance coefficient & sound and thermodynamics\\
Bulk liquid & fourth coefficient & isothermal cubic response\\
Periodic film & $f(\sigma/r)$ in the phase model & third sound and geometry\\ \hline
\end{tabular}
\end{center}

On an open stick a pulse of third sound can travel from one end to the other without there being a longitudinal winding number. Conversely, in the full crystal a single cycle can move every atom without transporting any net mass. In both examples it is the sum of the displacements, together with the boundary conditions, that decides what the twist can measure.

\phantomsection

\end{document}